\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage{aliascnt,placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The dimension-two threshold for quantum programming on compact homogeneous spaces}}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{proposition}{Proposition}{Propositions}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\newcommand{\resultref}[2]{\mbox{\hyperref[#2]{#1~\ref*{#2}}}}
\setlist[enumerate]{leftmargin=*,itemsep=4pt,topsep=5pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=5pt}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\theoremstyle{definition}
\newtheorem{question}{Question}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\spanlin}{span}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\vecop}{vec}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\out}{\mathrm{out}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\definecolor{inkblue}{RGB}{28,69,110}
\definecolor{inkgreen}{RGB}{30,102,84}
\definecolor{inkred}{RGB}{162,104,48}
\definecolor{inkcopper}{RGB}{162,104,48}
\tikzset{arr/.style={-{Latex[length=2mm]},thick},
 mathbox/.style={draw=inkblue,rounded corners=2pt,align=center,
 inner sep=7pt,fill=blue!2},
 smallmath/.style={font=\small,align=center}}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Quantum programming on homogeneous spaces]{The dimension-two threshold for quantum programming on compact homogeneous spaces}

\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 81P47, 81P16; Secondary 22C05, 14P05, 47L07}
\keywords{Quantum programming, compact groups, completely positive maps,
causal processes, sums of squares, positive realization}
\date{21 December 2026}

\begin{document}
\begin{abstract}
We characterize finite word-controlled quantum programs for continuous families of channels, instruments and causal processes of fixed finite causal type on compact groups.
Uniformly positive heralding is possible if and only if multiplication
of the Choi matrix by a strictly positive representative function gives
a finite matrix Hermitian sum of squares. The success probability can
then approach one in a single invocation, with equality of the
conditional process under every adaptive tester and reference system.
For a compact Lie group \(K\) and closed subgroup \(H\), every
representative family on \(K/H\) admits a program of any prescribed
constant success in \((0,1)\) exactly when \(\dim K/H\leq2\).
For \(H=\{1\}\), the allowed identity components are the trivial
group, the circle and the two-torus. Already on \(SU(2)\) a binary
measurement excludes every finite word program with success bounded
away from zero. For arbitrary compact groups the same classification
uses the dimensions of the homogeneous spaces in all finite-dimensional
unitary images.

For \(K\subset O(r)\) and integers \(m\geq r^2\), we construct unital completely positive
factorizations through matrices of size at most
\(\binom{r^2+m}{r^2}\), with completely bounded coefficient error
\(7r^3/m\). A positive margin permits inverse correction while
preserving every affine and causal normalization equation.
Arbitrary \(n\)-dimensional completely positive trace-preserving word
controls become unitary word controls in the same memory; genuine group actions use at most
\(n^2\) dimensions, or \(n\) for a connected torus.
The optimal finite classical error is a connected-component orbit
radius. Finally, a rational rank-\(43\) experiment admits no uniformly
successful finite quantum program, while every positive symmetric
output noise restores finite realization. A six-qubit noisy instance
has classical error at least \(1/6\) for every finite classical memory.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{table}[!htp]
\caption{Principal results. A realization reproduces the declared
probabilities or Choi matrices. A heralded realization does so
conditioned on its final success flag. All program controls precede
the external data.}
\label{tab:results}
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.235\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.16\textwidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
Continuous causal family & A positive representative denominator
and a matrix sum of Hermitian squares characterize finite programs
with uniformly positive success. Success can approach one.
& \resultref{Thm.}{thm:uniform-heralding}\\
Compact Lie group & Every representative causal family admits
constant-success programs precisely when the identity component has
dimension at most two.
& \resultref{Thm.}{thm:dimension-threshold}\\
Compact \(K\), closed \(H\) & The threshold holds on \(K/H\) in
every matrix quotient. Program states descend to the cosets.
& \resultref{Thm.}{thm:homogeneous}\\

Faithful orthogonal dimension \(r\) & Completely bounded error
\(7r^3/m\) in dimension at most \(\binom{r^2+m}{r^2}\).
A positive margin permits equality with all affine constraints.
& \resultref{Thm.}{thm:positive},\newline\resultref{Thm.}{thm:programming}\\
Continuous group observations & The connected-component orbit radius
is the optimal error over every finite classical simulator; a finite
permutation model attains it.
& \resultref{Thm.}{thm:classical}\\
\(n\)-dimensional CPTP word controls & Unitary word controls require
at most \(n\) dimensions. A genuine group action requires at most
\(n^2\), or \(n\) for a connected torus.
& \resultref{Cor.}{cor:memory-preserving},\newline\resultref{Prop.}{prop:terminal-lift}\\
A positive scalar outcome; a matrix sum of squares & The remaining
scalar outcomes form one normalized POVM. Matrix factors give
constant-success programs for a whole causal process.
& \resultref{Thm.}{thm:slack-sos},\newline\resultref{Thm.}{thm:comb-sos}\\
Positive denominators and direction parameters & Rational causal
families in group dimension at most two, and polynomial families on
\(S^2\), admit finite heralded programs.
& \resultref{Cor.}{cor:rational-process},\newline\resultref{Cor.}{cor:sphere-process}\\
Circle, degree \(d\ge1\) & Optimal dimension
\(\lceil d/(1-c)\rceil\) at success \(c\). Scalar probability
vectors admit deterministic measurements.
& \resultref{Prop.}{prop:circle-memory},\newline\resultref{Prop.}{prop:circle-measurement}\\
Rational predictive rank \(43\) & Uniform finite heralding fails at
zero noise. Symmetric noise gives finite quantum memory, with a
six-qubit instance and classical error \(1/6\).
& \resultref{Thm.}{thm:boundary}\\
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\section{Finite memory and positive realization}
\label{sec:introduction}

A controlled experiment specifies preparations, finite words of
operations, and terminal observations. A finite quantum realization
assigns density matrices to the preparations, completely positive
trace-preserving (CPTP) maps to the controls, and a fixed readout to each
measurement setting, so that their probabilities agree for every word.
For quantum data, the terminal readout is a processor with specified
input and output ports. The control word acts on the program before
the data arrive.

The obstruction to finite realization lies at the boundary of
positivity. Inverse convolution realizes every strictly positive
finite coefficient family, whereas a nonnegative leading Taylor form
can exclude every finite model. A final success flag connects these
two mechanisms through sums of squares.

\FloatBarrier

For a compact group \(K\), let \(K^\circ\) be its identity component
and let \(\mathcal R(K)\) be the algebra of \emph{representative
functions}: finite linear combinations of matrix coefficients of
continuous finite-dimensional unitary representations. Write
\[
 \Sigma_s(K)=\left\{\sum_{\ell=1}^Lh_\ell h_\ell^*:
 L<\infty,\ h_\ell\in\mathcal R(K)^s\right\}.
\]
These are the \emph{matrix Hermitian sums of squares}; for \(s=1\),
they are sums \(\sum_\ell|h_\ell|^2\).
A family with entries in \(\mathcal R(K)\) has finite coefficient
support.

A \emph{comb} is a quantum process with a fixed finite sequence of
input and output spaces and memory between rounds. Its Choi matrix
records its full action; the recursive trace equations are
\eqref{eq:causal-equations}. A \emph{heralded realization} has a final
success flag, and its conditional process agrees with the target.
The success probability is independent of the external data and of
every compatible adaptive tester, including reference systems.
A \emph{genuine} unitary program uses one continuous representation
\(U_gU_h=U_{gh}\). A unitary word program instead assigns a unitary
to each control and multiplies them in word order.

The no-programming theorem of Nielsen and Chuang
\cite{NielsenChuang} forces orthogonal program states for distinct
unitary channels implemented exactly with certainty. Here the
processor can depend on the family, and the program states form
one group orbit. A flag changes the problem even on \(SU(2)\).
Indeed any representative unitary matrix \(V(g)\) gives the
single Choi square \(\vecop(V(g))\vecop(V(g))^*\), so
\cref{thm:comb-sos} realizes the channel at every constant success
below one. The obstruction on the same group arises already for a
binary probability. The relevant dimension counts the independent
parameters of the homogeneous space on which the family is specified.

\subsection{A criterion for continuous causal families}

A positive representative denominator characterizes finite heralding
even when the target has infinitely many coefficient modes. The
criterion treats hidden controls and the quantum data interface
together.

\Needspace{13\baselineskip}
\begin{theorem}[Uniformly successful causal realization]
\label{thm:uniform-heralding}
Let \(R_n(g)\) be a continuous deterministic comb family of a
fixed finite causal type on a compact matrix group \(K\).
Fix a finite dense positive-word control menu. The following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item A finite CPTP word program, controlled before external data
arrive, has successful branch \(s_wR_n(k_w)\), with
\(\inf_w s_w>0\).
\item There is a real \(s\in\mathcal R(K)\), strictly positive on
\(K\), such that \(sR_n\in\Sigma_d(K)\), where \(d\) is the size of \(R_n\).
\item For every \(\varepsilon>0\), a finite genuine unitary
\(K\)-program realizes \(R_n(g)\) conditionally, with
success at least \(1-\varepsilon\) for every \(g\) and every
compatible tester.
\end{enumerate}
The flag is reported at the final round. The success in
\textup{(i)} may depend on the whole word, but is independent of
the external tester. All equalities include reference systems.
\end{theorem}

The factors in the numerator also determine a finite dimension bound
through
\cref{lem:dimension-ratio}.
In dimensions at most two, matrix factorization turns this condition
into the rationality criterion of \cref{cor:rational-process}.

\subsection{The dimension threshold for heralded realization}

\begin{theorem}[Dimension threshold for universal heralded realization]
\label{thm:dimension-threshold}
Let \(K\) be a compact matrix Lie group, with a fixed finite control
menu whose positive-word image is dense in \(K\). The following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\dim K^\circ\leq2\).
\item For every finite causal type, each deterministic comb family
whose Choi entries lie in \(\mathcal R(K)\) admits a finite
unitary program with any prescribed constant success \(0<c<1\).
The flag is reported at the final round, and the conditional process
agrees under every compatible tester and reference system.
\item Every binary representative-function probability vector on \(K\)
has a finite CPTP word realization with success uniformly
bounded away from zero.
\end{enumerate}
If \(\dim K^\circ\geq3\), condition \textup{(iii)} fails for a vector
\((p,1-p)\) with \(1-p\geq1/2\). The exclusion permits irreversible
hidden controls and success probabilities depending on the entire word.
\end{theorem}

The positive direction combines a normalized multiplication
construction with matrix factorization on the two-torus
\cite[Theorem 1.1]{DritschelKlepMcCulloughVolcic}.
The negative direction uses a non-SOS leading Taylor form in three
independent representative coordinates. Both directions, including
finite components, are proved in \cref{sec:dimension-threshold}.
Given a matrix factorization, its factor degree determines the program
bound in \cref{eq:comb-herald-resource}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
% Polynomial multiplication: a concrete triangular frequency carrier.
\begin{scope}[shift={(0,0)}]
\node[anchor=west,text=inkblue,font=\bfseries\small] at (0,4.55)
 {Two parameter directions};
\node[anchor=west] at (0,4.07)
 {\(R_n=\sum_\ell h_\ell h_\ell^*\), with polynomial columns};
\fill[inkcopper!10] (.65,.6)--(3.85,.6)--(.65,3.8)--cycle;
\fill[inkblue!10] (.65,.6)--(3.05,.6)--(.65,3.0)--cycle;
\draw[inkcopper,thick] (.65,.6)--(3.85,.6)--(.65,3.8)--cycle;
\draw[inkblue,thick] (.65,.6)--(3.05,.6)--(.65,3.0)--cycle;
\foreach \a in {0,...,4}{
 \foreach \b in {0,...,4}{
  \pgfmathtruncatemacro{\tot}{\a+\b}
  \ifnum\tot<5
   \ifnum\tot<4
    \fill[inkblue] ({.65+.8*\a},{.6+.8*\b}) circle (2pt);
   \else
    \fill[inkcopper] ({.65+.8*\a},{.6+.8*\b}) circle (2pt);
   \fi
  \fi
 }
}
\draw[-{Latex[length=1.6mm]},gray] (.4,.35)--(4.25,.35)
 node[right] {\(a\)};
\draw[-{Latex[length=1.6mm]},gray] (.4,.35)--(.4,3.95);
\node[left] at (.4,3.55) {\(b\)};
\draw[arr,inkgreen] (1.45,1.4)--(2.25,1.4)
 node[midway,below=2pt] {\(z_1\)};
\draw[arr,inkgreen] (1.45,1.4)--(1.45,2.2)
 node[midway,left=2pt] {\(z_2\)};
\node[anchor=west,text=inkblue] at (3.4,2.45) {\(H_N\)};
\draw[inkblue] (3.32,2.38)--(2.58,1.14);
\node[anchor=west,text=inkcopper] at (3.4,3.13) {\(H_{N+d}\)};
\draw[inkcopper] (3.32,3.06)--(2.75,1.72);
\node[anchor=west] at (0,-.18)
 {\(D_N=\dim H_N,\quad\lambda_N=D_{N+d}/D_N\longrightarrow1\)};
\node[anchor=west] at (0,-.75)
 {\(A_N=\lambda_N\sum_\ell M_{h_\ell}P_NM_{h_\ell}^*\)};
\node[anchor=west,text=inkgreen] at (0,-1.33)
 {\(c\lambda_N\leq1\quad\Longrightarrow\quad0\preceq cA_N\preceq T_n\)};
\node[anchor=west] at (0,-1.91)
 {\(T_n=Q(R_n),\qquad A_N[\overline{\psi_g}]=R_n(g)\)};
\end{scope}
% The ten cubic monomials: zero diagonal constraints isolate xyz.
\begin{scope}[shift={(8.05,0)}]
\node[anchor=west,text=inkcopper,font=\bfseries\small] at (0,4.55)
 {Three independent tangent directions};
\node[anchor=west] at (0,4.07)
 {\(M=z_3^{\mathsf T}Qz_3,\quad Q\succeq0\) would be required};
\draw[gray!60] (.15,.6)--(5.25,.6)--(2.7,3.55)--cycle;
\foreach \c in {1,2}{
 \draw[gray!25] ({.15+.85*\c},{.6+.98333*\c})--({5.25-.85*\c},{.6+.98333*\c});
}
\draw[gray!25] (1.85,.6)--(3.55,2.5667);
\draw[gray!25] (3.55,.6)--(1.85,2.5667);
\draw[gray!25] (1.0,1.5833)--(4.4,1.5833);
\foreach \x/\y/\lab/\pos in {
 .15/.6/x^3/left,5.25/.6/y^3/right,
 1/1.5833/x^2z/left,4.4/1.5833/y^2z/right,
 1.85/2.5667/xz^2/left,3.55/2.5667/yz^2/right}{
 \fill[gray!50] (\x,\y) circle (2pt);
 \draw[gray,line width=.6pt] ({\x-.07},{\y-.07})--({\x+.07},{\y+.07});
 \draw[gray,line width=.6pt] ({\x-.07},{\y+.07})--({\x+.07},{\y-.07});
 \node[\pos=2pt,text=gray] at (\x,\y) {\(\lab\)};
}
\foreach \x/\y/\lab/\pos in {
 1.85/.6/x^2y/below,3.55/.6/xy^2/below,2.7/3.55/z^3/right}{
 \fill[inkblue] (\x,\y) circle (2.4pt);
 \node[\pos=3pt,text=inkblue] at (\x,\y) {\(\lab\)};
}
\fill[inkcopper] (2.7,1.5833) circle (3pt);
\draw[inkcopper,thick] (2.7,1.5833) circle (.16);
\node[above=7pt,text=inkcopper] at (2.7,1.5833) {\(xyz\)};
\node[anchor=west] at (0,-.18)
 {\(M=x^4y^2+x^2y^4+z^6-3x^2y^2z^2\geq0\)};
\node[anchor=west,text=inkcopper] at (0,-.75)
 {\([x^2y^2z^2]M=Q_{xyz,xyz}=-3\)};
\node[anchor=west] at (0,-1.33)
 {\(p(g)=\varepsilon M(f_1(g),f_2(g),f_3(g))\)};
\node[anchor=west] at (0,-1.91)
 {\(s(1)>0:\quad \operatorname{in}_1(sp)=s(1)\varepsilon M(df_1,df_2,df_3)\)};
\end{scope}
\end{tikzpicture}
\caption{The two mechanisms behind the dimension threshold.
At left, the triangular frequency carrier
\(H_N=\operatorname{span}\{z_1^az_2^b:a,b\geq0,\ a+b\leq N\}\)
is shown for \(N=3,d=1\). Multiplying a Laurent factor column by
a character leaves its outer product unchanged and makes it polynomial.
Multiplication by a degree-\(d\) factor
lands in \(H_{N+d}\). The dimension ratio normalizes the positive
operator \(A_N\), while the complement \(T_n-cA_N\) forms the
failure branch of a deterministic comb. Here \(P_N\) is orthogonal
projection, \(Q\) is multiplication compression, and
\(\psi_g=e_{g,N+d}/\sqrt{D_{N+d}}\) is the normalized evaluation
vector; Choi contraction uses its conjugate.
At right, \(z_3\) is the column of ten cubic monomials, one per point. Zero coefficients of
\(M\) eliminate the six gray Gram rows, leaving four blue or copper
rows. The copper diagonal must then be negative. Independent
differentials \(df_1,df_2,df_3\) reproduce this obstruction in
\(T_1K\), and multiplication by a positive success function preserves
it. The notation \(\operatorname{in}_1\) means the first nonzero
homogeneous Taylor term at the identity.}
\label{fig:dimension-threshold}
\end{figure}
\FloatBarrier

\Needspace{11\baselineskip}
\subsection{The positive realization theorem}

Let \(K\subset O(r)\) be compact, let \(T_g\) denote its defining
representation, and let
\[
 \F=\spanlin_{\C}\{1,\ (T_g)_{ij}:1\leq i,j\leq r\}\subset C(K).
\]
We equip \(M_s(\F)\) with the norm
\(\norm{F}=\sup_{g\in K}\norm{F(g)}_{\op}\). For a linear map \(L\)
on \(\F\), its completely bounded norm is
\begin{equation}
 \norm{L}_{\cb}=\sup_{s\geq1}
 \norm{\id_{M_s}\otimes L}.
 \label{eq:cb-definition}
\end{equation}
A map is completely positive if all these matrix amplifications preserve
positive elements; it is unital if it sends the identity to the identity.
We abbreviate unital completely positive to UCP.

\begin{theorem}[Quantitative positive realization]
\label{thm:positive}
For every integer \(m\geq r^2\), there are a Hilbert space \(\HH_m\),
a continuous unitary representation \(U:K\to U(\HH_m)\), a unit vector
\(\psi_m\in\HH_m\), and UCP maps
\[
 Q_m:C(K)\longrightarrow B(\HH_m),
 \qquad
 S_m:B(\HH_m)\longrightarrow C(K)
\]
such that, with \(D_m=\dim\HH_m\),
\begin{align}
 D_m&\leq\binom{r^2+m}{r^2},&
 S_m(A)(g)&=\ip{U_g\psi_m}{A U_g\psi_m}, \label{eq:dimension-symbol}\\
 \norm{(S_mQ_m-I)|_{\F}}_{\cb}
 &\leq\delta_m:=\frac{7r^3}{m}. \label{eq:main-cb}
\end{align}
The composition \(C_m=S_mQ_m\) preserves \(\F\) and its constants.

Let \(F=(F_j)_j\) be a finite family of Hermitian matrix-valued functions
with entries in \(\F\), satisfying constant-coefficient affine linear
equations \(\Lambda(F)=c\). If
\begin{equation}
 \eta I\preceq F_j(g)\preceq I
 \quad\text{for all }j,g,\qquad 0<\eta\leq1,
 \label{eq:positive-margin}
\end{equation}
then
\begin{equation}
 m=\left\lceil\frac{14r^3}{\eta}\right\rceil,\qquad
 \widehat F_j=Q_m(C_m^{-1}F_j)
 \label{eq:exact-positive-lift}
\end{equation}
give positive matrices satisfying
\begin{equation}
 \Lambda(\widehat F)=I_{D_m}\otimes c,\qquad
 S_m(\widehat F_j)=F_j.
 \label{eq:affine-exact}
\end{equation}
Tensor factors in these equations are placed according to their declared
matrix blocks. Partial traces and direct-sum outcome constraints are
included among the permitted affine equations.
\end{theorem}

Theorem~\ref{thm:positive} is proved in
\cref{sec:quantization}. Its estimate depends only on \(r\) and \(m\).
It is uniform over compact subgroups, including finite and disconnected
groups. The inverse in \eqref{eq:exact-positive-lift} is taken only on
the finite coefficient space \(\F\); the positive margin controls the
family to which that inverse is applied.

For a finite preparation set \(I\), a readout \(y\) with outcome set
\(B_y\), and probability functions \(p_{iyb}\in\F\), a quantum
realization has states \(\rho_i\), POVMs \((E_{yb})_{b\in B_y}\), and
one unitary representation \(U\), with probabilities
\begin{equation}
 \widehat p_{iyb}(g)=\Tr(E_{yb}U_g\rho_iU_g^*).
 \label{eq:quantum-experiment}
\end{equation}
Total variation is
\(\TV(p,q)=\frac12\sum_b|p_b-q_b|\).

\begin{corollary}[Finite memory for reversible observations]
\label{cor:scalar}
For every such probability family and \(m\geq r^2\), there is a
realization \eqref{eq:quantum-experiment} of dimension at most
\begin{equation}
 |I|\binom{r^2+m}{r^2}
 \label{eq:scalar-dimension}
\end{equation}
with \(\sup_{i,y,g}\TV(p_{iy}(g),\widehat p_{iy}(g))\leq\delta_m\).
If every outcome that is not identically zero in its preparation/readout
block is at least \(\eta>0\), the realization has zero error for
\(m=\lceil14r^3/\eta\rceil\). It then uses at most
\begin{equation}
 \left\lceil \log_2|I|+
 r^2\log_2\!\left(e\left(1+\frac{m}{r^2}\right)\right)\right\rceil
 =O\!\left(\log|I|+r^2\log\frac {2r}\eta\right)
 \label{eq:qubits}
\end{equation}
qubits.
\end{corollary}

Every original generator \(a\) acts as one compiled unitary \(U_{k_a}\);
therefore a word \(w=a_t\cdots a_1\) acts as \(U_{k_w}\).
The bound in the corollary is independent of \(t\).
The parameter \(r\) can be the rank of the complete predictive Hankel
matrix, by \cref{thm:predictive}.

\subsection{Programs, composition, and charged resources}

A classical simulator uses fixed stochastic control matrices; a quantum
simulator uses fixed completely positive trace-preserving (CPTP) maps.
The hidden controls may be irreversible and may distinguish words that
have the same observable group element. The reductions below retain
all marked observations while eliminating this redundant dynamics.

A channel or process call consumes its program. For \(N\) calls,
preparing \(N\) program copies charges the controls used on each copy.
The dimension bounds count program memory; data ports, causal memory,
gate synthesis and computational time remain separate resources.
Intermediate measurements are included through their declared
instrument or comb interfaces, with state updates and output ports
retained.

\subsection{Relation to earlier work}

Finite-dimensional realization from a predictive Hankel matrix and
positive realization through invariant cones are established foundations.
Monr\`as and Winter characterize stationary completely positive
realizations through compatible semidefinite-representable mapping
cones \cite{MonrasWinter}; their treatment retains the cone of liftable
transformations, which is essential for a specified quotient.
Compact group closures also occur in measure-once quantum automata
\cite{DerksenJeandelKoiran}.

The positive maps in \cref{thm:positive} are finite compressions of
multiplication operators and their orbit symbols. Leimbach proves
convergence of UCP Peter--Weyl compressions and slice maps for compact
quantum groups, including ordinary compact groups
\cite[Sections 7--7.1]{Leimbach}. Our coefficient estimate is explicit
in the dimension of a faithful orthogonal representation, holds in
completely bounded norm, and admits a finite inverse correction that
preserves the normalization equations. Aloy, Galley, Jones, Ludescher
and M\"uller prove uniform approximation of all continuous circle
probability vectors by finite-spin quantum models
\cite[Theorem 8]{AloyEtAl}. The arbitrary compact-group estimates and
positive channel and comb lifts below concern the corresponding
matrix-valued problem.

Equivariant semidefinite lifts and invariant sums-of-squares spaces
are related by the work of Fawzi, Saunderson and Parrilo
\cite{FawziSaundersonParrilo}. Here the multiplication construction also
enforces common POVM normalization and the recursive Choi trace
constraints. Positive domination by a deterministic comb then makes
a matrix SOS into a final-flag realization.
The bivariate matrix factorization theorem of Dritschel, Klep,
McCullough and Vol\v{c}i\v{c}
\cite{DritschelKlepMcCulloughVolcic} gives the boundary
factorization used in \cref{thm:dimension-threshold}.
Its stronger surface theorem also gives \cref{cor:sphere-process}.
Programming group-covariant channels is studied by Gschwendtner, Bluhm
and Winter \cite{GschwendtnerBluhmWinter}. Our parameterized channel
family is assumed to have finite coefficient support; its data input
and output representations need not obey a covariance equation.
The operational comparison language for channels and more general
processes is developed by Jen\v{c}ov\'a \cite{Jencova}, while strategy
norms quantify discrimination of causal processes \cite{Gutoski}.

The compact-corner proofs use the established reversible structure of
stochastic semigroups \cite{Schwarz} and the Choi--Effros product on a
UCP projection range \cite{ChoiEffros,BatkaiEtAl}. Selecting a
minimum-rank corner of the joint observable/hidden semigroup and
averaging its hidden kernel yields both the sharp classical radius and
the memory-preserving unitary-word conversion. The construction preserves
all the declared observations even when the original hidden maps do
not descend to the observable group.

Finite predictive rank alone does not imply finite quantum
realizability. Fanizza, Lumbreras and Winter give finite-rank
counterexamples through nonsemialgebraic invariant cones
\cite{FanizzaLumbrerasWinter}. The example in
\cref{sec:boundary} has compact reversible controls and a local
sum-of-squares obstruction. Its algebraic mechanism is related to the
Motzkin leading-term obstruction on the three-torus used by Charina,
Putinar, Scheiderer and St\"ockler \cite{CharinaEtAl}.
On the circle, the loss of $d$ Fourier modes determines the optimal
program dimension $\lceil d/(1-c)\rceil$ for degree $d\ge1$ and
constant success $0<c<1$. A phase channel attains the bound.
For scalar probabilities a normalized measurement exists even when
every outcome vanishes somewhere. We give the two constructions in
\cref{prop:circle-memory,prop:circle-measurement}. A constant family
uses one program dimension.

\section{From reversible experiments to compact groups}
\label{sec:predictive}

Fix a finite preparation set \(I\), a finite control alphabet \(A\), and
finitely many terminal readouts \(y\), each with a finite outcome set
\(B_y\). The data are
\begin{equation}
 p_{iyb}(w)\geq0,\qquad \sum_{b\in B_y}p_{iyb}(w)=1
 \quad(w\in A^*).
 \label{eq:word-data}
\end{equation}
The empty word is included. Products are in chronological operator
order: \(vu\) means that \(u\) is applied first and \(v\) second.
The predictive Hankel matrix is
\begin{equation}
 H_{(y,b,v),(i,u)}=p_{iyb}(vu).
 \label{eq:hankel}
\end{equation}
Its rank over \(\R\) is the \emph{predictive rank}. It involves all
future words, rather than a finite truncation.

We call the controls operationally reversible if, for each \(a\in A\),
an available word \(\bar a\) satisfies
\begin{equation}
 p_{iyb}(va\bar a u)=p_{iyb}(vu)
 =p_{iyb}(v\bar a a u)
 \quad\text{for every }i,y,b,u,v.
 \label{eq:operational-inverse}
\end{equation}
This condition is stated entirely in terms of observations.

\begin{theorem}[Minimal compact realization]
\label{thm:predictive}
Suppose \eqref{eq:hankel} has finite rank \(r\geq1\) and
\eqref{eq:operational-inverse} holds. There are a real vector space
\(V\) of dimension \(r\), preparation vectors \(s_i\), linear
functionals \(\ell_{yb}\), and a faithful compact group
\(K\subset O(r)\), generated densely by the control matrices \(k_a\),
such that
\begin{equation}
 p_{iyb}(w)=\ell_{yb}(k_w s_i).
 \label{eq:coefficient-realization}
\end{equation}
The representation is reachable and observable. Before choosing its
invariant inner product, it is unique up to a real change of coordinates.
\end{theorem}

\begin{proof}
Let \(V\) be the span of the columns of \(H\), viewed as functions of
the future-test index. Denote the column \((i,u)\) by \(s_{i,u}\) and
define \(T_a s_{i,u}=s_{i,au}\). A relation among the columns remains
zero after this extension: testing it at the future word \(va\)
gives the required extended relation. Thus \(T_a\) is
well defined. Put \(s_i=s_{i,\varnothing}\), and let \(\ell_{yb}\)
evaluate at the empty future word and outcome \((y,b)\).
Then \(p_{iyb}(w)=\ell_{yb}(T_w s_i)\).

The vectors \(T_u s_i\) span \(V\), while the functionals
\(\ell_{yb}T_v\) separate it. These are reachability and
observability. A map between two such minimal realizations that sends
each reachable vector to its counterpart is well defined because
every relation is detected by the same future tests. It is bijective
and intertwines the controls, proving uniqueness.

By \eqref{eq:operational-inverse}, reachability and observability give
\(T_aT_{\bar a}=T_{\bar a}T_a=I_V\). Hence the word image is a group.
Choose reachable vectors \(s_{i_j,u_j}\) forming a basis of \(V\),
and future-test functionals
\(\lambda_l=\ell_{y_l b_l}T_{v_l}\) forming a basis of \(V^*\).
For every word \(w\),
\begin{equation}
 \lambda_l(T_ws_{i_j,u_j})=p_{i_jy_lb_l}(v_lwu_j)\in[0,1].
 \label{eq:uniform-matrix-bound}
\end{equation}
The changes from these fixed bases to ordinary matrix coordinates
are fixed. Thus all matrices \(T_w\) are uniformly bounded.
Their inverses are word matrices and obey the same bound.

The matrix closure \(K\) is compact. The common inverse bound keeps
the least singular value uniformly positive, so all its elements are
invertible. Continuity of multiplication and inversion makes \(K\)
a compact group, faithful by its definition as the image on
\(V\). Average any positive definite inner product over Haar probability
on \(K\). In an orthonormal basis for this invariant inner product,
\(K\subset O(r)\). The probability identities extend continuously
to \(K\).
\end{proof}

Finite informationally complete input preparations and output effects
can mark the coefficients of a channel. A fixed causal process can
likewise be marked by a finite complete family of causal testers.
The same reduction then places all of its Choi coordinates in one
coefficient space. Positivity and the causal trace equations remain
additional data of that process. The rank and reversibility conditions quantify over the whole
interface.

\section{Positive compression with a uniform coefficient bound}
\label{sec:quantization}

We prove \cref{thm:positive} by constructing a central polynomial kernel
on \(K\). A Euclidean packing estimate controls its concentration
uniformly over the subgroup. Centrality then converts the second moment
into a completely bounded bound on the entire coefficient space.

\subsection{A polynomial approximate identity}

Let \(\mu\) be Haar probability and define
\begin{equation}
 d(g)=\norm{I-T_g}_F,\qquad
 a(g)=\frac{1+r^{-1}\Tr T_g}{2}
     =1-\frac{d(g)^2}{4r},\qquad q_m(g)=a(g)^m.
 \label{eq:kernel-polynomial}
\end{equation}
Here \(\norm{\cdot}_F\) is the Frobenius norm, and \(0\leq a(g)\leq1\).
The functions \(q_m\) are central and invariant under inversion.
Put
\begin{equation}
 Z_m=\int_Kq_m^2\,d\mu>0,\qquad
 \kappa_m=\frac{q_m^2}{Z_m},\qquad
 C_mf(x)=\int_K\kappa_m(g)f(xg)\,d\mu(g).
 \label{eq:central-convolution}
\end{equation}
The strict inequality for \(Z_m\) follows from \(q_m(1)=1\) and
continuity. The map \(C_m\) is unital and completely positive.

\begin{lemma}[Uniform concentration]
\label{lem:concentration}
For every compact subgroup \(K\subset O(r)\) and \(m\geq r^2\),
\begin{equation}
 \int_K\kappa_m(g)\norm{I-T_g}_F^2\,d\mu(g)
 <\frac{13r^3}{m}.
 \label{eq:second-moment}
\end{equation}
\end{lemma}

\begin{proof}
Write \(n=r^2\), and let \(B(t)=\{g:d(g)\leq t\}\).
For \(s\geq1\), a maximal \(t\)-separated subset of \(B(st)\)
has at most \((1+2s)^n\) points. Indeed, the ambient Euclidean
balls of radius \(t/2\) centered at these points are disjoint and
lie in a ball of radius \((s+1/2)t\) in \(\R^n\).
The radius-\(t\) group balls around the centers cover \(B(st)\).
Left translations preserve both Frobenius distance and Haar measure,
so
\begin{equation}
 \mu(B(st))\leq(1+2s)^n\mu(B(t)).
 \label{eq:haar-packing}
\end{equation}

Choose \(t^2=rn/m\). On \(B(t)\), since \(n/(4m)\leq1/4\),
\begin{equation}
 q_m^2\geq(1-n/(4m))^{2m}\geq e^{-2n/3}.
 \label{eq:kernel-lower}
\end{equation}
The last inequality follows from
\(\log(1-x)\geq-x/(1-x)\geq-4x/3\) for \(0\leq x\leq1/4\).
Everywhere, \(q_m(g)^2\leq e^{-md(g)^2/(2r)}\).
The part of the second moment with \(d<3t\) is at most \(9t^2\).
By \eqref{eq:haar-packing} and \eqref{eq:kernel-lower}, the annulus
\(jt\leq d<(j+1)t\), \(j\geq3\), contributes at most
\begin{equation}
 t^2(j+1)^2\bigl[(2j+3)e^{\,2/3-j^2/2}\bigr]^n.
 \label{eq:annulus}
\end{equation}
For \(b_j=(2j+3)e^{2/3-j^2/2}\), one has \(b_3<1/5\) and
\(b_{j+1}/b_j<1/25\) for \(j\geq3\). Since \(n\geq1\) and
\((j+1)^2\leq16\,2^{j-3}\), the sum in \eqref{eq:annulus},
divided by \(t^2\), is at most
\begin{equation}
 \frac{16}{5}\sum_{l\geq0}(2/25)^l=\frac{80}{23}<4.
 \label{eq:tail-sum}
\end{equation}
Adding the two regions gives a bound below \(13t^2=13r^3/m\).
\end{proof}

\begin{lemma}[Completely bounded coefficient estimate]
\label{lem:cb}
The convolution in \eqref{eq:central-convolution} preserves \(\F\) and
satisfies \(\norm{(C_m-I)|_\F}_{\cb}\leq7r^3/m\).
If \(\delta_m<1\), then \(C_m|_\F\) is invertible and
\begin{equation}
 \norm{C_m^{-1}-I}_{\cb,\F}
 \leq\frac{\delta_m}{1-\delta_m}.
 \label{eq:inverse-bound}
\end{equation}
\end{lemma}

\begin{proof}
Let \(\pi\) run over the distinct irreducible representations in the
complexification of \(T\), with dimensions \(d_\pi\).
Schur's lemma, centrality, and inversion symmetry give
\begin{equation}
 \int_K\kappa_m(g)\pi(g)\,d\mu(g)=\alpha_\pi I,\qquad
 \alpha_\pi\in\R,\qquad
 d_\pi(1-\alpha_\pi)
   =\frac12\int_K\kappa_m(g)\norm{I-\pi(g)}_F^2\,d\mu(g).
 \label{eq:fourier-multiplier}
\end{equation}
The isotypic Fourier projection \(P_\pi\) on \(C(K)\) is convolution
by \(d_\pi\overline{\chi_\pi}\), up to the immaterial choice of
left or right convention. Integration of translations at every matrix
level gives
\begin{equation}
 \norm{P_\pi}_{\cb}\leq d_\pi\int_K|\chi_\pi|\,d\mu\leq d_\pi,
 \label{eq:fourier-projection-norm}
\end{equation}
because character orthogonality gives \(\norm{\chi_\pi}_2=1\).
On \(\F\), constants contribute zero and
\(C_m-I=\sum_\pi(\alpha_\pi-1)P_\pi\). Consequently,
\begin{align}
 \norm{(C_m-I)|_\F}_{\cb}
 &\leq\sum_\pi d_\pi(1-\alpha_\pi) \notag\\
 &\leq\frac12\int_K\kappa_m(g)\norm{I-T_g}_F^2\,d\mu(g)
 <\frac{13r^3}{2m}\leq\delta_m. \label{eq:cb-sum}
\end{align}
The second inequality uses that every distinct \(\pi\) occurs in
\(T\) with multiplicity at least one. The Neumann series on \(\F\),
with the same estimate at every matrix level, proves
\eqref{eq:inverse-bound}.
\end{proof}

\subsection{Finite compression and preservation of normalization}

Let \(\HH_m\subset L^2(K,\mu)\) consist of restrictions to \(K\) of
complex polynomials of total degree at most \(m\) in the \(r^2\)
entries of \(T_g\). It is the quotient by polynomials vanishing on
\(K\), so
\begin{equation}
 D_m=\dim\HH_m\leq\binom{r^2+m}{r^2}.
 \label{eq:polynomial-dimension}
\end{equation}
Both left and right translations preserve \(\HH_m\). In particular,
\((U_xf)(g)=f(x^{-1}g)\) defines a continuous unitary representation
there. Let \(P_m\) be the orthogonal projection onto \(\HH_m\), and set
\begin{equation}
 \psi_m=\frac{q_m}{\sqrt{Z_m}},\qquad
 Q_m(f)=P_mM_f|_{\HH_m},\qquad
 S_m(A)(x)=\ip{U_x\psi_m}{A U_x\psi_m},
 \label{eq:compression}
\end{equation}
where \(M_f\) denotes multiplication by \(f\).
Compression of the multiplication representation is UCP.
The symbol map is UCP because evaluation at each \(x\) is a vector
state. A change of variables gives
\begin{equation}
 S_mQ_mf(x)=
 \int_K|\psi_m(x^{-1}g)|^2f(g)\,d\mu(g)
 =C_mf(x).
 \label{eq:compression-symbol}
\end{equation}

\begin{proof}[Proof of \cref{thm:positive}]
Equations \eqref{eq:polynomial-dimension},
\eqref{eq:compression-symbol}, and \cref{lem:cb} prove the first
part. For the second, \(\delta_m\leq\eta/2\) and
\eqref{eq:inverse-bound} imply, at each required matrix size,
\begin{equation}
 \norm{C_m^{-1}F_j-F_j}
 \leq\frac{\delta_m}{1-\delta_m}\norm{F_j}
 \leq\frac{\eta}{2-\eta}\leq\eta.
 \label{eq:margin-repair}
\end{equation}
The inverse preserves the involution, so \(C_m^{-1}F_j\) is Hermitian
and positive. Because it fixes constants and acts entrywise, it
commutes with every constant-coefficient linear map \(\Lambda\).
The same is true of compression, with a constant replaced by its tensor
product with \(I_{\HH_m}\). This proves positivity and the affine
equations in \eqref{eq:affine-exact}. Finally,
\(S_mQ_mC_m^{-1}F_j=F_j\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(2.65,2.25)}]
\fill[inkblue!5] (0,0) circle (1.9);
\fill[inkgreen!10] (0,0) circle (1.14);
\draw[inkblue,thick] (0,0) circle (1.9);
\draw[inkgreen,dashed] (0,0) circle (1.14);
\draw[-{Latex[length=1.5mm]},gray] (-2.2,0)--(2.25,0) node[right] {\(x\)};
\draw[-{Latex[length=1.5mm]},gray] (0,-2.1)--(0,2.15) node[above] {\(z\)};
\fill[inkcopper!12] (.76,0) circle (.76);
\draw[inkcopper,dashed] (.76,0) circle (.76);
\fill[inkblue] (.76,0) circle (2.5pt);
\node[below=3pt,inkblue] at (.76,0) {\(F\)};
\fill[inkcopper] (1.02,.49) circle (2.5pt);
\node[above right=1pt,inkcopper] at (1.02,.49) {\(\widetilde F\)};
\draw[arr,inkcopper] (.76,0)--(1.02,.49);
\node[inkcopper] at (1.44,-.73) {\(2\eta\)};
\node[inkgreen,anchor=east] at (-.45,-1.05) {\(1-2\eta\)};
\node[inkblue,anchor=south west] at (-1.9,1.45) {\(x^2+z^2\leq1\)};
\end{scope}
\node[align=center] at (2.65,-.35)
 {\(F=\tfrac12(I+x\sigma_x+z\sigma_z)\)\\[3pt]
  \(\lambda_{\min}(F)\geq\eta,\quad
    \|\widetilde F-F\|\leq\eta\)};
\node[anchor=west,inkblue,font=\bfseries\small] at (6.35,4.5)
 {The same affine constraint at every matrix level};
\node[anchor=west] at (6.35,3.8)
 {\(\widetilde F=C_m^{-1}F\succeq0,\qquad
    \Lambda(\widetilde F)=c\)};
\node[anchor=west] at (6.35,2.8)
 {\(\displaystyle
   \widehat F=(P_m\otimes I_s)M_{\widetilde F}(P_m\otimes I_s)
       \succeq0\)};
\node[anchor=west] at (6.35,1.8)
 {\(\displaystyle
   \Lambda(\widehat F)=\underbrace{I_{D_m}}_{\text{program}}\otimes c\)};
\node[anchor=west] at (6.35,.7)
 {\(\displaystyle V_g=|U_g\psi_m\rangle\otimes I_s\)};
\node[anchor=west,inkgreen] at (6.35,-.2)
 {\(\displaystyle V_g^*\widehat F V_g
   =C_m(C_m^{-1}F)(g)=F(g)\)};
\end{tikzpicture}
\caption{Inverse correction stays inside the positive cone and on the
same affine slice. The left panel is the real qubit section: the unit
disk is positivity, the inner disk imposes a spectral margin \(\eta\),
and the correction ball has Bloch radius \(2\eta\). Here
\(\sigma_x,\sigma_z\) are the Pauli matrices. At right, compression
preserves positivity and replaces a scalar normalization by its tensor
product with the program identity. The coefficient inverse and the
symbol cancel. The completely bounded estimate proves these statements
under every matrix amplification.}
\label{fig:positive-lift}
\end{figure}

\begin{proof}[Proof of \cref{cor:scalar}]
For one preparation, put \(E_{yb}=Q_m(p_{iyb})\) and use the pure orbit
of \(\psi_m\). The effects are positive and sum to the identity.
For each subset \(B\subset B_y\), the function
\(\sum_{b\in B}p_{iyb}\) lies in \(\F\cap[0,1]\).
Applying \cref{lem:cb} to every such subset bounds total variation by
\(\delta_m\), without a factor depending on the number of outcomes.

Under the margin hypothesis replace \(p_{iyb}\) by
\(C_m^{-1}p_{iyb}\). Theorem~\ref{thm:positive} makes the effects
positive and normalized, with the prescribed probabilities. An identically zero outcome is
represented by the zero effect. For all preparations simultaneously,
use the direct sum of \(|I|\) copies of \(\HH_m\), with
\begin{equation}
 \rho_i=|i\rangle\langle i|\otimes
        |\psi_m\rangle\langle\psi_m|,
 \quad U_g^{\mathrm{all}}=I_{\C^{I}}\otimes U_g,\quad
 E_{yb}=\bigoplus_{i\in I}Q_m(C_m^{-1}p_{iyb}).
 \label{eq:preparation-direct-sum}
\end{equation}
For approximation the inverse is omitted. The binomial estimate
\(\binom{n+m}{n}\leq[e(1+m/n)]^n\) proves \eqref{eq:qubits}.
\end{proof}

\section{Channels, instruments, and fixed causal processes}
\label{sec:processes}

The positive realization theorem acts entrywise and commutes with fixed
linear constraints. The relevant constraints for quantum processes are
partial-trace equations. We specify the Choi convention because it
determines which orbit state is physically inserted into a program port.

For a channel \(\Phi:M_a\to M_b\), the output-first Choi matrix and its
normalized version are
\begin{equation}
 J_\Phi=\sum_{i,j=1}^a\Phi(|i\rangle\langle j|)
                    \otimes|i\rangle\langle j|,
 \qquad \omega_\Phi=\frac{J_\Phi}{a}.
 \label{eq:choi-convention}
\end{equation}
Complete positivity and trace preservation are equivalent to
\begin{equation}
 J_\Phi\succeq0,\qquad
 \Tr_{\out}J_\Phi=I_a;
 \quad\text{hence}\quad
 \omega_\Phi\succeq0,\quad\Tr\omega_\Phi=1,\quad
 \Tr_{\out}\omega_\Phi=I_a/a.
 \label{eq:choi-normalization}
\end{equation}
The reconstruction formula uses the input transpose:
\(\Phi(X)=\Tr_{\mathrm{in}}[J_\Phi(I_b\otimes X^T)]\).

A deterministic \(n\)-round comb has input spaces \(X_j\), output
spaces \(Y_j\), and positive Choi blocks \(R_j\), in port order
\(Y_j,X_j,\ldots,Y_1,X_1\), satisfying
\begin{equation}
 \Tr_{Y_j}R_j=I_{X_j}\otimes R_{j-1},\qquad R_0=1.
 \label{eq:causal-equations}
\end{equation}
These equations characterize sequential quantum channels with finite
memory \cite[Theorem 5]{ChiribellaEtAl}. A compatible causal tester may
use auxiliary systems, intermediate controls, and classical adaptation.
For the difference of two deterministic \(n\)-round combs,
one half of the strategy norm \(\norm{\cdot}_{\diamond n}\) is the
largest change in the probability of an outcome of a compatible
binary tester \cite{Gutoski}. At \(n=1\), this is the usual
one-half diamond norm.

\begin{theorem}[Positive programming of quantum processes]
\label{thm:programming}
Let \(K\subset O(r)\), and suppose that the entries of a
parameterized process lie in \(\F\).

\begin{enumerate}[label=\textup{(\roman*)}]
\item For a channel family \(\Phi_g:M_a\to M_b\), every \(m\geq r^2\)
admits one fixed CPTP processor
\(\mathcal P_m:M_{D_m}\otimes M_a\to M_b\), with
\(D_m\leq\binom{r^2+m}{r^2}\), and program states
\begin{equation}
 \pi_g=|\overline{U_g\psi_m}\rangle
       \langle\overline{U_g\psi_m}|,
 \label{eq:conjugate-program}
\end{equation}
such that
\begin{equation}
 \sup_{g\in K}\frac12
 \norm{\mathcal P_m(\pi_g\otimes\,\cdot\,)-\Phi_g}_{\diamond}
 \leq\delta_m.
 \label{eq:channel-error}
\end{equation}
If the normalized Choi matrices satisfy
\(\omega_{\Phi_g}\succeq\eta I\), the processor reproduces the family for
\(m=\lceil14r^3/\eta\rceil\).

\item The same statements hold for complete finite instruments, with
the outcome register and all quantum output ports retained. The
margin hypothesis requires a common lower bound on each retained normalized
Choi outcome block.

\item For a family of deterministic \(n\)-round combs \(R_n(g)\),
the same program dimension gives one fixed causal processor,
receiving the program in its first round, such that
\begin{equation}
 \sup_{g\in K}\frac12
 \norm{R_n^{\mathcal P}[\pi_g]-R_n(g)}_{\diamond n}
 \leq\delta_m.
 \label{eq:comb-error}
\end{equation}
Put \(A_n=\prod_{j=1}^n\dim X_j\). If
\(R_n(g)/A_n\succeq\eta I\), the realization has zero error for
\(m=\lceil14r^3/\eta\rceil\).
\end{enumerate}
All equalities are preserved after adjoining any reference system.
The error in \eqref{eq:comb-error} concerns one whole comb invocation.
\end{theorem}

\subsection{Channels and the conjugated program}

\begin{proof}[Proof of \cref{thm:programming}\textup{(i)}]
The matrix \(aQ_m(\omega_\Phi)\), after reordering its tensor factors
as output \(\otimes\) (program \(\otimes\) input), is positive and
has output partial trace \(I_{D_m}\otimes I_a\).
It is therefore the Choi matrix of a fixed CPTP processor.
Let \(v_g=U_g\psi_m\). Its program contraction is
\begin{align}
 J_{\mathcal P_m(\pi_g\otimes\,\cdot\,)}
 &=a\,\Tr_{\mathrm{prog}}
   \bigl[(|v_g\rangle\langle v_g|\otimes I_{ba})
                 Q_m(\omega_\Phi)\bigr] \notag\\
 &=a(C_m\omega_\Phi)(g)
   =\int_K\kappa_m(h)J_{\Phi_{gh}}\,d\mu(h).
 \label{eq:choi-program-contraction}
\end{align}
The first line uses \(\pi_g^T=|v_g\rangle\langle v_g|\).
Thus the physical program is the conjugated vector in
\eqref{eq:conjugate-program}, updated by the genuine representation
\(\overline U\).

Fix any input state, any reference system, and any output effect.
The corresponding test probability for \(\Phi_g\) belongs to
\(\F\cap[0,1]\). Its change under \eqref{eq:choi-program-contraction}
is at most \(\delta_m\), by \cref{lem:cb}. Taking the supremum
over these tests proves \eqref{eq:channel-error}. This argument
introduces no factor from the dimensions of the data ports.

Under the margin hypothesis, apply \cref{thm:positive} to
\(\omega_\Phi\). The inverse-corrected matrix
\(\widetilde\omega=C_m^{-1}\omega_\Phi\) is positive and still has
partial trace \(I_a/a\). The processor with Choi matrix
\(aQ_m(\widetilde\omega)\) has contraction \(J_{\Phi_g}\).
Equality of Choi matrices is equality of channels on all matrices,
and therefore also on every ancillary extension.
\end{proof}

The margin in the theorem is measured on the density matrix
\(\omega_\Phi\). If an unnormalized Choi margin is given instead,
it must be divided by \(a\). Thus physical input and output
dimensions can enter through the stated margin even though the
coefficient and test-probability estimates have no extra
dimension factor.

\subsection{Complete instruments and adaptive replacement}

\begin{proof}[Proof of \cref{thm:programming}\textup{(ii)}]
Represent an instrument as the channel
\begin{equation}
 X\longmapsto\bigoplus_{b\in B}\Phi_{g,b}(X),
 \qquad
 \omega_g=\bigoplus_{b\in B}\frac{J_{\Phi_{g,b}}}{a},
 \qquad
 \sum_b\Tr_{\out}J_{\Phi_{g,b}}=I_a.
 \label{eq:instrument-blocks}
\end{equation}
Both \(Q_m\) and \(C_m^{-1}\) preserve the indicated blocks.
The channel proof therefore applies to the classical outcome and
quantum output together. Identically zero branches are assigned
zero CP maps. Each other block must satisfy
the declared margin.
\end{proof}

A programmed instrument can be inserted into a later quantum
protocol, with future operations chosen from its classical outcome.
Equality preserves the entire resulting state and outcome
distribution. Replacing \(N\) approximate channel or instrument calls
one at a time gives terminal total variation at most
\(\min\{1,N\delta_m\}\). Indeed, each fixed remaining protocol is a
channel tester, so one replacement changes its outcome probabilities
by at most \(\delta_m\); the triangle inequality completes the
argument.

\subsection{Causal normalization at the program input}

\begin{proof}[Proof of \cref{thm:programming}\textup{(iii)}]
Let \(A_j=\prod_{\ell=1}^j\dim X_\ell\), and set
\(\omega_j=R_j/A_j\). Iterating \eqref{eq:causal-equations} shows
that each \(\omega_j\) is a density matrix and
\begin{equation}
 \Tr_{Y_j}\omega_j(g)
  =\frac{I_{X_j}}{\dim X_j}\otimes\omega_{j-1}(g).
 \label{eq:normalized-causality}
\end{equation}
The lower blocks have entries in \(\F\) because they are partial
traces of the top block. Apply the same \(Q_m\) to every block and
define
\begin{equation}
 R_j^{\mathcal P}=A_jQ_m(\omega_j).
 \label{eq:program-comb-blocks}
\end{equation}
The program factor is an additional input in the first round.
At that round,
\(\Tr_{Y_1}R_1^{\mathcal P}=I_{X_1}\otimes I_{D_m}\).
At every later round,
\(\Tr_{Y_j}R_j^{\mathcal P}=I_{X_j}\otimes R_{j-1}^{\mathcal P}\).
Thus these positive blocks obey the deterministic-comb
equations on the enlarged input type, and the causal realization
theorem gives one fixed sequential processor.

Feeding the conjugated program \(\pi_g\) contracts
\eqref{eq:program-comb-blocks} to \(C_mR_j(g)\) at every round.
For any compatible causal tester, its outcome probability is a
fixed linear functional of \(R_n(g)\), hence a function in
\(\F\cap[0,1]\). The coefficient bound gives \eqref{eq:comb-error}
after taking the supremum over all these tests.

If \(\omega_n(g)\succeq\eta I\), then
\(C_m^{-1}\omega_n\) is positive. Inverse convolution preserves
\eqref{eq:normalized-causality}, and its lower blocks are positive
partial traces of this top block. Replacing every \(\omega_j\) in
\eqref{eq:program-comb-blocks} by \(C_m^{-1}\omega_j\) therefore
gives a deterministic causal processor whose program contraction
is \(R_j(g)\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[inkblue,thick,fill=inkblue!5] (2.8,1.2) rectangle (4.2,3.05);
\draw[inkblue,thick,fill=inkblue!5] (8.0,1.2) rectangle (9.4,3.05);
\node at (3.5,2.15) {\(\mathcal P_1\)};
\node at (8.7,2.15) {\(\mathcal P_2\)};
\draw[arr] (.7,1.65)--(2.8,1.65) node[midway,above] {\(X_1\)};
\draw[arr,inkblue] (4.2,1.65)--(6,1.65) node[midway,above] {\(Y_1\)};
\draw[arr] (4.2,2.65)--(8,2.65) node[midway,above] {memory \(M_1\)};
\draw[arr] (6.5,.2)--(6.5,1.65)--(8,1.65)
 node[pos=.78,above] {\(X_2\)};
\draw[arr,inkblue] (9.4,1.65)--(12.6,1.65) node[midway,above] {\(Y_2\)};
\draw[arr,inkgreen,line width=1pt] (.7,.2)--(3.5,.2)--(3.5,1.2);
\node[anchor=north west,inkgreen] at (.7,.05)
 {program \(P:\ \pi_g=|\overline{U_g\psi_m}\rangle
 \langle\overline{U_g\psi_m}|\)};
\node[anchor=west] at (.7,3.7)
 {\(R_j^{\mathcal P}=Q_m(R_j)\), with one coefficient map for all prefixes};
\draw[gray!50] (.7,-.65)--(12.6,-.65);
\node[anchor=west] at (.7,-1.35)
 {\(\displaystyle
 \Tr_{Y_1}R_1^{\mathcal P}
   =I_{X_1}\otimes\textcolor{inkgreen}{I_P}\)};
\node[anchor=west] at (6.65,-1.35)
 {\(\displaystyle
 \Tr_{Y_2}R_2^{\mathcal P}
   =I_{X_2}\otimes R_1^{\mathcal P}\)};
\node[anchor=west] at (.7,-2.25)
 {\(\displaystyle
 R_j^{\mathcal P}[\pi_g]=C_mR_j(g),\qquad
 \sup_{\text{compatible binary testers}}
   |\widehat p(g)-p(g)|\leq\delta_m\)};
\end{tikzpicture}
\caption{The program enters the first round of a sequential processor.
The first trace equation therefore contains \(I_P\), and every later
prefix retains that same program input. The wires display a two-round
realization of the positive compressed Choi blocks; \(M_1\) is its
internal memory. Every tester probability is a single coefficient
function, so the error \(\delta_m\) applies to the whole invocation,
including adaptive tests and reference systems.}
\label{fig:causal}
\end{figure}

\subsection{Continuous process families}

The finite compression also applies when the process has infinitely
many coefficient modes. In that case its modulus of continuity
replaces the finite-band estimate.

\begin{proposition}[Approximation from an operational modulus]
\label{prop:continuous-process}
Let \(R(g)\) be any continuous deterministic comb family of a fixed
finite causal type on \(K\subset O(r)\), and set
\begin{equation}
 d(g,h)=\norm{T_g-T_h}_F,\qquad
 \omega(t)=
 \sup_{d(g,h)\leq t}\frac12\norm{R(g)-R(h)}_{\diamond n}.
 \label{eq:operational-modulus}
\end{equation}
There are finite unitary programs of dimension at most
\(\binom{r^2+m}{r^2}\), \(m\geq r^2\), whose uniform error satisfies
\begin{equation}
 \sup_g\frac12\norm{\widehat R_m(g)-R(g)}_{\diamond n}
 \leq\int_K\kappa_m(h)\omega(d(1,h))\,d\mu(h)
 \leq\inf_{t>0}\left\{\omega(t)+\frac{13r^3}{mt^2}\right\}.
 \label{eq:continuous-error}
\end{equation}
In particular, finite programs are uniformly dense among continuous
families. If \(\omega(t)\leq L t^\alpha\), \(0<\alpha\leq2\), the
error is at most \(L(13r^3/m)^{\alpha/2}\).
\end{proposition}

\begin{proof}
Compress every continuous causal prefix by \(Q_m\).
Unitality preserves \eqref{eq:causal-equations}, and the conjugated
program gives
\(\widehat R_m(g)=\int\kappa_m(h)R(gh)\,d\mu(h)\).
Convexity of the strategy norm proves the first inequality.
The half-distance of two deterministic combs is at most one.
Split the integral at \(d(1,h)=t\), and use
\(\Pr_{\kappa_m}\{d(1,h)>t\}\leq
\mathbb E_{\kappa_m}d(1,h)^2/t^2<13r^3/(mt^2)\).
Uniform continuity gives convergence. The Hölder assertion follows
from
\(\mathbb E d^\alpha\leq(\mathbb E d^2)^{\alpha/2}\).
\end{proof}

\subsection{Charged resources and composition}

For a word \(w=a_t\cdots a_1\), the program updates multiply
to \(U_{k_w}\) or \(\overline U_{k_w}\). Hence word length does
not enter \eqref{eq:main-cb}. A fresh program is required for each
processor invocation. Preparing \(N\) copies by the original control
interface charges \(Nt\) uses of the declared generators.
Each invocation consumes its own program copy.

For scalar terminal observations, independent copies, resets, and
classical adaptation between completed experiments have total
variation error at most \(\min\{1,N\delta_m\}\). One can prove this
by coupling successive outcomes while their earlier records agree.
For channels and combs, the same estimate follows from successive
replacement in their operational norms, allowing arbitrary compatible
quantum contexts. When each programmed call agrees with its target, so does every such
finite composition. Intermediate irreversible observations belong to the
comparison only when their state updates and output ports are among
the declared operations.

For the compiled controls the group identities hold as matrix
equalities. If an implemented
generator differs from its compiled unitary channel by diamond norm
at most \(\varepsilon_0\), telescoping a length-\(t\) word adds at
most \(t\varepsilon_0/2\) to terminal total variation. Construction
of dense matrices, Haar integration, gate synthesis, and computational
time remain implementation resources in addition to the finite
memory estimates.

\section{Optimal error of finite classical memory}
\label{sec:classical}

Let \(K\) now be a compact Lie group with a finite control menu
\(a\mapsto k_a\) whose positive-word products are dense.
For each preparation \(i\) and readout \(y\), let
\(f_{iy}:K\to\Delta_{d_y}\) be continuous, where
\(\Delta_d=\{z\in\R^d:z\geq0,\ \sum_bz_b=1\}\).
Fix a norm \(\norm{\cdot}_y\) on each output space.
A finite classical simulator consists of distributions
\(\alpha_i\in\Delta_n\), column-stochastic control matrices \(T_a\),
and column-stochastic readout matrices \(R_y\), with error
\begin{equation}
 \operatorname{err}(T,\alpha,R)
  =\sup_{w,i,y}\norm{f_{iy}(k_w)-R_yT_w\alpha_i}_y.
 \label{eq:classical-error}
\end{equation}
The supremum includes all finite words. This definition permits
irreversible and observationally redundant hidden dynamics.

\begin{theorem}[Sharp classical approximation]
\label{thm:classical}
Let \(K^\circ\) be the identity component, and write
\(F=K/K^\circ\). For \(c\in F\), define
\begin{equation}
 \rho_{iy,c}
 =\min_{z\in\Delta_{d_y}}\ 
    \max_{gK^\circ=c}\norm{f_{iy}(g)-z}_y.
 \label{eq:coset-radius}
\end{equation}
Then
\begin{equation}
 \inf_{\substack{n<\infty\\\text{classical simulators}}}
 \operatorname{err}(T,\alpha,R)
  =\max_{i,y,c}\rho_{iy,c}.
 \label{eq:sharp-classical}
\end{equation}
The optimum is attained by a simulator whose controls are
permutations, with at most \(|I|\,|F|\) states.
For binary readouts and total variation,
\begin{equation}
 \inf\operatorname{err}
 =\frac12\max_{i,y,c}
       \left(\max_{gK^\circ=c}p_{iy}(g)
             -\min_{gK^\circ=c}p_{iy}(g)\right).
 \label{eq:binary-radius}
\end{equation}
\end{theorem}

The proof extracts a compact group from an arbitrary hidden
semigroup. Its classical image acts on a finite polytope and is
therefore finite. This forces one hidden matrix to accompany every
observable point in a connected-component coset.

\subsection{A minimum-rank compact group corner}

\begin{lemma}[Minimum-rank corner]
\label{lem:corner}
Let \(K\) be compact metrizable, let \(V\) be finite dimensional,
and let
\(\mathcal S\subset K\times\End(V)\) be a compact semigroup whose
projection onto \(K\) is onto. There is an element \(e=(1,P)\)
of minimum matrix rank with \(P^2=P\).
The corner \(G=e\mathcal S e\) is a compact group, with identity
\(e\), and still projects onto \(K\).
\end{lemma}

\begin{proof}
Choose \((k_0,A)\in\mathcal S\) of minimum matrix rank \(q\).
All powers of \(A\) are uniformly bounded. Its eigenvalues have
modulus at most one, and its unit-circle eigenvalues have no
nontrivial Jordan blocks. Simultaneous recurrence in the compact
group consisting of the cyclic closure of \(k_0\) and the finitely
many peripheral eigenvalue circles gives integers \(m_j\to\infty\)
for which \(k_0^{m_j}\to1\) and every peripheral phase tends to one.
The contracting blocks tend to zero. Hence
\begin{equation}
 (k_0^{m_j},A^{m_j})\longrightarrow (1,P)\in\mathcal S,
 \qquad P^2=P.
 \label{eq:corner-idempotent}
\end{equation}
Its rank is at most \(q\), and minimality gives equality.

Every \((k,B)\in e\mathcal S e\) has
\(PB=BP=B\), rank at most \(q\), and, by minimality, rank
\(q\). Its restriction to \(\ran P\) is invertible and determines
the full map because \(B=BP\). Thus \(G\) embeds as a compact
subsemigroup of \(K\times\operatorname{GL}(\ran P)\).
The matrix restrictions and their inverses are bounded on this
compact set. For a fixed element, all eigenvalues therefore have
modulus one and their Jordan blocks are trivial. Recurrence of
these phases together with the first group coordinate gives powers
tending to the identity; their preceding powers tend to its inverse.
Closedness retains the inverse in \(G\). Thus \(G\) is a compact
group. Multiplication by \(e\) leaves the first coordinate unchanged,
so its projection onto \(K\) remains onto.
\end{proof}

\subsection{A common hidden matrix on each component}

\begin{proof}[Proof of \cref{thm:classical}]
Fix an \(n\)-state simulator of error \(\varepsilon\).
The joint closure
\begin{equation}
 \mathcal S=\overline{\{(k_w,T_w):w\in A^*\}}
       \subset K\times\mathsf{Stoch}_n
 \label{eq:joint-stochastic}
\end{equation}
is a compact semigroup, and continuity extends its error inequality:
\begin{equation}
 \norm{f_{iy}(k)-R_yT\alpha_i}_y\leq\varepsilon
 \quad\bigl((k,T)\in\mathcal S\bigr).
 \label{eq:marked-error}
\end{equation}
Apply \cref{lem:corner}. Its idempotent \(P\) and every second
coordinate \(B\) of \(G\) are stochastic, as are their group
inverses in the corner.

The second-coordinate image \(G_{\mathrm{cl}}\) acts bijectively on
the polytope
\begin{equation}
 P\Delta_n=\conv\{Pe_1,\ldots,Pe_n\}.
 \label{eq:corner-polytope}
\end{equation}
It permutes the finitely many vertices. The action is faithful
because those vertices span \(\ran P\), and \(B=BP\) is determined
on that space. Hence \(G_{\mathrm{cl}}\) is finite.

Let \(L\) be the kernel of \(G\to G_{\mathrm{cl}}\), and let \(N\)
be its image under \(G\to K\). Compactness makes \(N\) closed;
normality follows because \(G\to K\) is onto.
The quotient \(K/N\) is a quotient of
\(G/L\cong G_{\mathrm{cl}}\), so \(N\) has finite index and
contains \(K^\circ\). Thus \((h,P)\in G\) for every
\(h\in K^\circ\). Given a lift \((k,B)\in G\),
\begin{equation}
 (kh,B)=(k,B)(h,P)\in G\subset\mathcal S
 \quad(h\in K^\circ).
 \label{eq:common-classical-matrix}
\end{equation}
In \eqref{eq:marked-error}, the one distribution
\(z=R_yB\alpha_i\) therefore approximates the entire orbit
\(f_{iy}(kK^\circ)\) within \(\varepsilon\).
It follows that \(\varepsilon\geq\rho_{iy,kK^\circ}\), proving
the lower bound.

For attainment, choose a minimizing center \(z_{iy,c}\) in each
compact simplex. Use hidden states \((i,c)\in I\times F\).
Preparation \(i\) starts at \((i,1_F)\), and control \(a\) acts by
the permutation
\((i,c)\mapsto(i,\overline{k_a}c)\).
Readout \(y\) at state \((i,c)\) outputs \(z_{iy,c}\).
Its error is at most \(\max\rho_{iy,c}\), which the lower bound
makes optimal. For a binary readout, the optimal center of an
interval is its midpoint, proving \eqref{eq:binary-radius}.
\end{proof}

\begin{corollary}[Finite classical realization]
\label{cor:classical-exact}
A finite classical simulator exists if and only if every
\(f_{iy}\) is constant on each connected component of \(K\).
This condition is also equivalent to arbitrarily accurate uniform
approximation by finite classical simulators.
If \(K\) is the faithful compact closure of a reachable and
observable realization, these conditions are equivalent to \(K\)
being finite.
\end{corollary}

\begin{proof}
The first assertions follow from the attained error formula.
In a minimal realization, component constancy gives, for
\(h\in K^\circ\), every reachable vector \(T_us_i\), and every
future-test functional \(\ell_{yb}T_v\),
\begin{equation}
 \ell_{yb}T_v(T_h-I)T_us_i=0.
 \label{eq:minimal-component}
\end{equation}
Indeed, \(k_vhk_u\) and \(k_vk_u\) belong to the same component.
Reachability and observability imply \(T_h=I\).
Faithfulness therefore gives \(K^\circ=\{1\}\).
A compact Lie group with trivial identity component is finite.
Conversely, a finite \(K\) has the finite tracking realization
used in the proof of \cref{thm:classical}.
\end{proof}

When \(K\) is connected, one state per preparation attains the
optimal error, with outputs independent of the controls.
This is an assertion about a
fixed finite simulator and a uniform error over unbounded word
length. A prescribed finite horizon permits different memory
requirements, and an external uncounted clock changes the model.

\section{Unitary realization with controlled memory}
\label{sec:unitary-reduction}

The compact-corner argument also applies to quantum simulators, but
its reversible range is a finite \(C^*\)-algebra rather than a
polytope. Averaging the kernel of the map to the observable group
makes the resulting action depend continuously on that group.
This step is needed when a hidden simulator contains redundant
coordinates or implements the same observable element by several
different channels.

\begin{theorem}[Continuous unitary reduction]
\label{thm:unitary-reduction}
Let \(K\) be compact metrizable, and let a finite control menu have
dense positive-word image in \(K\). Let
\(f_{iyb}:K\to[0,1]\) be continuous probability functions for
finite preparation and readout menus. Suppose a simulator
on \(\C^n\) has states \(\rho_i\), arbitrary CPTP controls \(T_a\),
and POVMs \((E_{yb})_b\), so that
\begin{equation}
 \Tr(E_{yb}T_w(\rho_i))=f_{iyb}(k_w)
 \quad\text{for every word }w.
 \label{eq:exact-cptp-word}
\end{equation}
There is a finite-dimensional \(C^*\)-algebra \(B\), with
\(\dim_{\C}B\leq n^2\), a continuous genuine action
\(\gamma:K\to\Aut(B)\), states \(\omega_i\), and POVMs
\((F_{yb})_b\subset B\), such that
\begin{equation}
 f_{iyb}(k)=\omega_i(\gamma_{k^{-1}}(F_{yb})).
 \label{eq:algebra-realization}
\end{equation}
Consequently the same experiment has a realization by a continuous
genuine unitary representation of \(K\) on a Hilbert space of
dimension at most \(n^2\). Each declared control is used once.
\end{theorem}

The source data here are continuous compact-group functions, so the
reduction also applies to families of infinite predictive rank. In
particular it applies to the group in \cref{thm:predictive}.

\subsection{The Choi--Effros algebra and the observable quotient}

\begin{proof}
Let \(\mathsf{Chan}_n\) be the compact set of CPTP maps on \(M_n\),
compactness following from the positive Choi description with a fixed
partial trace. Form the joint semigroup
\begin{equation}
 \mathcal S=\overline{\{(k_w,T_w):w\in A^*\}}
       \subset K\times\mathsf{Chan}_n.
 \label{eq:joint-cptp}
\end{equation}
Continuity extends the marked equalities:
\begin{equation}
 \Tr(E_{yb}T(\rho_i))=f_{iyb}(k)
 \quad\bigl((k,T)\in\mathcal S\bigr).
 \label{eq:marked-cptp}
\end{equation}
By \cref{lem:corner}, there are a CPTP projection \(P\) and a
compact group \(G=e\mathcal S e\), \(e=(1,P)\), projecting onto
\(K\). Every second coordinate \(F\) of \(G\) is CPTP and has a
CPTP inverse within the corner. Its identity map there is \(P\).

The trace adjoint \(P^*\) is a UCP projection. The Choi--Effros range
theorem states that
\begin{equation}
 A=P^*(M_n),\qquad x\circ y=P^*(xy),
 \label{eq:choi-effros}
\end{equation}
is a \(C^*\)-algebra with the inherited involution, unit, matrix
order, and operator-space norm \cite{ChoiEffros,BatkaiEtAl}.
Its complex dimension is \(\rank P\leq n^2\).
For \(g=(k,F)\in G\), the restriction \(F^*|_A\) is a UCP
isomorphism with UCP inverse. Such a map is a
\(*\)-automorphism: applying the Schwarz inequality to the map and
its inverse forces equality in Schwarz, and polarization gives
multiplicativity. Define
\begin{equation}
 \beta_g=(F^{-1})^*|_A.
 \label{eq:hidden-action}
\end{equation}
The inverse compensates the reversal under adjoints, so
\(\beta_{gh}=\beta_g\beta_h\).

Let \(N=\ker(G\to K)\). Its fixed algebra and Haar expectation are
\begin{equation}
 B=A^N,\qquad Q_N(x)=\int_N\beta_n(x)\,dn.
 \label{eq:fixed-algebra}
\end{equation}
The map \(Q_N\) is UCP. Since \(N\) is normal, \(G\) preserves
\(B\), and its action on \(B\) factors through \(G/N\cong K\).
This gives a continuous action \(\gamma:K\to\Aut(B)\).
Continuity follows from the compact quotient topology and requires
no choice of a lift of individual elements of \(K\).

Define
\begin{equation}
 \omega_i(x)=\Tr(\rho_i x)\quad(x\in B),\qquad
 F_{yb}=Q_N(P^*E_{yb}).
 \label{eq:reduced-state-effect}
\end{equation}
The inherited order makes the \(\omega_i\) states and the \(F_{yb}\)
normalized POVMs. Fix a lift \(g=(k,F)\in G\). For every
\(n\in N\), the expression
\(\omega_i(\beta_{g^{-1}}\beta_n(P^*E_{yb}))\) is a marked
observation of a corner element whose first coordinate is \(k\).
Equation \eqref{eq:marked-cptp} makes it equal to \(f_{iyb}(k)\).
Integrating over \(N\) proves \eqref{eq:algebra-realization}.

To obtain a genuine unitary representation, write
\(B\cong\bigoplus_jM_{d_j}\), and let
\(\tau=\sum_j\Tr_{d_j}\). Every automorphism preserves \(\tau\),
since it can permute only matrix summands of equal size.
Write \(\omega_i(x)=\tau(D_i x)\), with \(D_i\succeq0\) and
\(\tau(D_i)=1\). On
\(\HH=L^2(B,\tau)\), put
\begin{equation}
 U_kx=\gamma_k(x),\qquad
 \xi_i=\sqrt{D_i},\qquad
 \widehat E_{yb}=L_{F_{yb}},
 \label{eq:standard-unitary}
\end{equation}
where \(L_F\) is left multiplication in \(B\).
The operators \(U_k\) form a continuous genuine unitary
representation, and the \(L_{F_{yb}}\) form POVMs. Moreover,
\begin{equation}
 \ip{U_k\xi_i}{L_{F_{yb}}U_k\xi_i}
 =\tau(\gamma_k(D_i)F_{yb})
 =\omega_i(\gamma_{k^{-1}}F_{yb})
 =f_{iyb}(k).
 \label{eq:standard-probability}
\end{equation}
The Hilbert dimension is
\(\dim\HH=\sum_jd_j^2=\dim_{\C}B\leq n^2\).
\end{proof}

\subsection{Unitary controls without a memory increase}

The dimension of the abstract algebra and the dimension of a faithful
Hilbert representation give two different bounds. The latter can be
read directly from the positive cone that the corner inherited from
\(M_n\).

\begin{corollary}[Memory-preserving unitary word controls]
\label{cor:memory-preserving}
Under the hypotheses of \cref{thm:unitary-reduction}, the experiment
has a realization by one unitary per declared control on a Hilbert
space of dimension at most \(n\). Consequently its minimum
Hilbert memory is the same for arbitrary CPTP controls and unitary
word controls. Preparations may be mixed.

If \(K\) is a connected torus, the unitaries may be chosen to form a
genuine continuous representation of \(K\) in that same dimension.
For a general compact group the genuine representation bound remains
\(n^2\).
\end{corollary}

\begin{proof}
Write \(B=\bigoplus_jM_{d_j}\), and put \(D=\sum_jd_j\).
Choose \(D\) orthogonal minimal projections \(e_1,\ldots,e_D\) in
\(B\) with sum 1. Their images in the concrete operator system
\(B\subset M_n\) satisfy
\begin{equation}
 E_\ell\succeq0,\qquad \norm{E_\ell}=1,\qquad
 \sum_{\ell=1}^D E_\ell=I_n.
 \label{eq:concrete-minimal-effects}
\end{equation}
The norm equality uses the inherited Choi--Effros norm.
Take unit eigenvectors \(E_\ell v_\ell=v_\ell\). Positivity gives,
for \(t\ne\ell\),
\begin{equation}
 0\leq\ip{v_\ell}{E_t v_\ell}
 \leq\ip{v_\ell}{(I-E_\ell)v_\ell}=0,
 \qquad E_t v_\ell=0.
 \label{eq:orthogonal-minimal-vectors}
\end{equation}
The vectors \(v_\ell,v_t\) are eigenvectors of the Hermitian
matrix \(E_\ell\) with eigenvalues 1 and 0. They are orthogonal,
so
\begin{equation}
 D=\sum_jd_j\leq n.
 \label{eq:faithful-dimension}
\end{equation}

Represent \(B\) block diagonally on
\(H_0=\bigoplus_j\C^{d_j}\).
An automorphism permutes equal-sized blocks and acts within them
by unitary conjugation. Choose a unitary \(V_a\) implementing
\(\gamma_{k_a}\) for each declared generator. Then
\(\operatorname{Ad}(V_w)|_B=\gamma_{k_w}\).
The block-diagonal densities \(D_i\) and effects \(F_{yb}\) give
\begin{equation}
 \Tr(F_{yb}V_wD_iV_w^*)
 =\tau(F_{yb}\gamma_{k_w}(D_i))
 =f_{iyb}(k_w).
 \label{eq:memory-preserving-probability}
\end{equation}
Since unitary controls are CPTP, the two minimum dimensions agree.
Products representing the same group element may differ by an
operator in the commutant of \(B\). Their conjugations therefore
agree on every retained state and effect.

Now let \(K=\T^q\). Connectedness prevents permutations of the
matrix blocks. On one block the infinitesimal action has Hermitian
generators \(H_1,\ldots,H_q\). Commuting derivations imply
\([H_i,H_j]\in\C I\), and its trace is zero, so the \(H_j\)
commute. For the period \(2\pi\) in coordinate \(j\),
\(\exp(2\pi iH_j)\) is scalar. Shift \(H_j\) by any one of its
eigenvalues times \(I\). Its new eigenvalues are integers.
The shifts preserve commutation, and
\begin{equation}
 V_\theta=\exp\!\left(i\sum_{j=1}^q\theta_jH_j\right)
 \label{eq:torus-inner-lift}
\end{equation}
is now a genuine representation of \(\T^q\) implementing the
block action. Taking the direct sum proves the torus assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west,inkblue,font=\bfseries\small] at (.1,4.4)
 {The observable quotient \(G/N\)};
\foreach \x/\lab in {1.6/g,4.7/h}{
 \fill[inkblue!5] (\x,2.8) ellipse (1.25 and .68);
 \draw[inkblue] (\x,2.8) ellipse (1.25 and .68);
 \node[above,inkblue] at (\x,3.48) {\(\lab N\)};
 \foreach \dx/\dy in {-.58/-.1,.05/.3,.64/-.2}
  \fill[inkblue] ({\x+\dx},{2.8+\dy}) circle (2pt);
 \draw[arr,gray] (\x,2.0)--(\x,.8);
}
\node[anchor=west] at (.1,1.4) {\(G\to K\)};
\draw[thick] (.35,.55) .. controls (2.6,.15) and (4,.85) .. (6,.55);
\fill[inkgreen] (1.6,.42) circle (2.8pt);
\fill[inkgreen] (4.7,.66) circle (2.8pt);
\node[below=3pt] at (1.6,.42) {\(k\)};
\node[below=3pt] at (4.7,.66) {\(\ell\)};
\node[anchor=west] at (.1,-.55)
 {\(\omega_i(\beta_{g^{-1}}\beta_nP^*E)=f_i(k)\quad(n\in N)\)};
\node[anchor=west,inkgreen,font=\bfseries\small] at (7.15,4.4)
 {Kernel averaging preserves every marked value};
\draw[inkcopper,thick] (10.1,2.65) ellipse (1.9 and .8);
\foreach \angle in {20,105,180,260,325}{
 \coordinate (o\angle) at ({10.1+1.9*cos(\angle)},{2.65+.8*sin(\angle)});
 \fill[inkcopper] (o\angle) circle (2pt);
 \draw[-{Latex[length=1.2mm]},inkcopper!70] (o\angle)--(10.1,2.65);
}
\fill[inkgreen] (10.1,2.65) circle (3pt);
\node[below=4pt,inkgreen] at (10.1,2.65) {\(Q_Nx\)};
\node[above=3pt,inkcopper] at (10.1,3.45) {\(\{\beta_nx:n\in N\}\)};
\node[anchor=west] at (7.15,1.3)
 {\(\displaystyle Q_Nx=\int_N\beta_n(x)\,dn\in B=A^N\)};
\node[anchor=west] at (7.15,.35)
 {\(\pi=Q_NP^*:M_n\to B,\quad
   \pi_*:B_*\to M_n\ \text{is CPTP}\)};
\node[anchor=west] at (7.15,-.55)
 {\(\gamma_k=\beta_g|_B,\qquad
   Q_N\beta_g=\gamma_kQ_N\)};
\draw[gray!50] (.1,-1.05)--(14,-1.05);
\node[anchor=west] at (.1,-1.7)
 {\(\displaystyle B=\bigoplus_jM_{d_j},\qquad
   \underbrace{\sum_jd_j\leq n}_{\text{unitary word memory}},\qquad
   \underbrace{\sum_jd_j^2\leq n^2}_{\text{genuine group memory}}\)};
\end{tikzpicture}
\caption{Averaging the hidden kernel removes the choice of a lift.
Each left oval denotes one coset of \(N=\ker(G\to K)\); its points
have the same observable parameter and marked probabilities. At right,
Haar averaging projects the positive orbit of \(x=P^*E\) onto the
fixed algebra.
The descended action is continuous by the compact quotient topology.
The predual map \(\pi_*\) retains the original quantum data interface.
The two dimensions at the bottom count a faithful block representation
and the standard Hilbert representation of the same algebra.}
\label{fig:compact-quotient}
\end{figure}

\subsection{Analytic obstructions and uniformly successful heralding}

The algebra \(\mathcal R(K)\) was defined in the introduction.
For a scalar function, a Hermitian sum of squares is
\(\sum_j|h_j|^2\) with \(h_j\in\mathcal R(K)\).
Its behavior at a zero gives the obstruction used below.

\begin{corollary}[Sum-of-squares necessity]
\label{cor:sos-necessity}
Under the hypotheses of \cref{thm:unitary-reduction}, every outcome
function is a finite Hermitian sum of squares in \(\mathcal R(K)\).
If \(K\) is a compact Lie group, then at any zero the first nonzero
homogeneous Taylor term of that outcome is a sum of squares of
real homogeneous polynomials.
For \(K=\T^d\), the factors may be taken to be Laurent polynomials.
\end{corollary}

\begin{proof}
In the unitary realization, decompose
\(\rho_i=\sum_l v_lv_l^*\) and
\(E_{yb}=\sum_j w_jw_j^*\). Then
\begin{equation}
 f_{iyb}(g)=\sum_{j,l}|w_j^*U_gv_l|^2.
 \label{eq:matrix-coefficient-sos}
\end{equation}
The factors are representative functions. On a compact Lie group
they are real analytic. At a zero all factors vanish. If the first
nonzero term has degree \(2s\), taking the degree-\(s\) homogeneous
parts of the real and imaginary factors gives the required real
sum of squares; lower-degree nonzero squared terms could not cancel.
On a torus, every finite-dimensional continuous unitary
representation is a direct sum of characters, so its coefficients
are Laurent polynomials.
\end{proof}

Uniform heralding retains this obstruction even when success is
allowed to depend on the full word.

\begin{proposition}[Word-dependent success]
\label{prop:word-heralding}
In the setting of \cref{thm:unitary-reduction}, suppose the finite
CPTP simulator has successful effects \(E_{iyb}\succeq0\), with
\(E_{iy,\mathrm s}=\sum_bE_{iyb}\preceq I\), such that
\begin{equation}
 \Tr(E_{iyb}T_w(\rho_i))
 =f_{iyb}(k_w)\Tr(E_{iy,\mathrm s}T_w(\rho_i)),
 \qquad
 \Tr(E_{iy,\mathrm s}T_w(\rho_i))\geq s_0>0
 \label{eq:word-heralding}
\end{equation}
for every word. There are finite-unitary accepted probabilities
\(a_{iyb}\) and success functions \(s_{iy}\) on \(K\) satisfying
\begin{equation}
 a_{iyb}(g)=s_{iy}(g)f_{iyb}(g),\qquad s_{iy}(g)\geq s_0.
 \label{eq:descended-heralding}
\end{equation}
The unitary carrier has dimension at most \(n^2\).
For a compact Lie group the functions \(a_{iyb}\) and \(s_{iy}\)
are analytic Hermitian sums of squares. A non-SOS first nonzero
homogeneous term at a zero of some \(f_{iyb}\) therefore excludes
every such simulator.
\end{proposition}

\begin{proof}
The multiplied identity and lower bound in
\eqref{eq:word-heralding} extend continuously to the joint
semigroup \(\mathcal S\). Form \(P,G,A,N,B\) as in the preceding
proof and use the effects
\begin{equation}
 F_{iyb}=Q_NP^*E_{iyb},\qquad
 F_{iy,\mathrm s}=\sum_bF_{iyb}\preceq I_B.
 \label{eq:herald-effects}
\end{equation}
For a fixed \(g\in K\), every integrand in the kernel average
comes from a corner element with first coordinate \(g\).
The same factor \(f_{iyb}(g)\) passes through the average.
Thus the quantities
\begin{equation}
 a_{iyb}(g)=\omega_i(\gamma_{g^{-1}}F_{iyb}),\qquad
 s_{iy}(g)=\omega_i(\gamma_{g^{-1}}F_{iy,\mathrm s})
 \label{eq:accepted-functions}
\end{equation}
obey \eqref{eq:descended-heralding}, including its lower bound.
Add \(I_B-F_{iy,\mathrm s}\) as a failure effect and apply the
standard unitary realization \eqref{eq:standard-unitary}.
If a target outcome vanishes at \(g_0\), multiplication by the
analytic function \(s_{iy}\) multiplies its leading homogeneous
term by \(s_{iy}(g_0)>0\). Corollary~\ref{cor:sos-necessity}
then proves the obstruction.
\end{proof}

The common lower bound \(s_0\) is used when passing to the
compact closure. Positive success at each word without a uniform
bound does not imply \eqref{eq:descended-heralding}.

\subsection{Preserving quantum inputs and causal processors}

The algebra reduction preserves a full channel or causal process
when the controls act on its program before the external data arrive.
The concrete projection onto \(B\) gives the required positive lift.

\begin{proposition}[Terminal and causal processor lift]
\label{prop:terminal-lift}
Let an \(n\)-dimensional program have preparations \(\rho_i\),
fixed CPTP controls \(T_a\), and a fixed terminal CPTP processor
\(\mathcal P:M_n\otimes M_a\to M_b\).
Suppose that a continuous channel family on a compact metrizable
group satisfies
\begin{equation}
 \mathcal P(T_w(\rho_i)\otimes X)=\Phi_{i,k_w}(X)
 \quad\text{for all }i,w,X,
 \label{eq:terminal-processor}
\end{equation}
with dense positive-word control image.
The same complete channels have a program with unitary word
controls in dimension at most \(n\), or a genuine continuous
unitary \(K\)-program in dimension at most \(n^2\).
For a connected torus the genuine-action bound is \(n\).
The same conclusions hold for complete instruments and for
fixed causal processors receiving the program before their first
external input.
\end{proposition}

\begin{proof}
Choose finitely many density matrices spanning the Hermitian
input space and effects spanning the Hermitian output space.
Their binary tests induce POVMs on the original program.
The proof of \cref{thm:unitary-reduction} gives the concrete
UCP projection
\begin{equation}
 \pi=Q_NP^*:M_n\longrightarrow B.
 \label{eq:program-ucp-projection}
\end{equation}
Write \(B=\bigoplus_jM_{d_j}\) and
\(\tau=\sum_j\Tr_{d_j}\).
Its CPTP predual \(\pi_*:B_*\to M_n\) is determined by
\begin{equation}
 \Tr(\pi_*(D)X)=\tau(D\pi(X)).
 \label{eq:predual-lift}
\end{equation}
Complete positivity uses the inherited matrix order on the
Choi--Effros range.

For the dimension-\(n\) conclusion, represent \(B\) on
\(H_0=\bigoplus_j\C^{d_j}\), with
\(D=\dim H_0\leq n\), and let \(\Pi_j\) be its block projections.
The pinching channel
\begin{equation}
 \mathcal R_0:B(H_0)\longrightarrow B_*,
 \qquad \mathcal R_0(Z)=\bigoplus_j\Pi_jZ\Pi_j
 \label{eq:block-density-reduction}
\end{equation}
fixes each block-diagonal program density.
Use the unitaries from \cref{cor:memory-preserving} and replace
the processor by
\(\mathcal P\circ((\pi_*\mathcal R_0)\otimes\id)\).
Every selected test now evaluates the reduced effect \(\pi(E)\)
on \(\gamma_g(D_i)\), which is its original probability.
The tests span the channel space, so equality holds on all input
matrices and all reference-system extensions.

For a genuine action of an arbitrary \(K\), use
\(\HH=L^2(B,\tau)\cong
\bigoplus_j(\C^{d_j}\otimes\C^{d_j})\).
The CPTP channel
\begin{equation}
 \mathcal R(Z)=\bigoplus_j
     \Tr_{\mathrm{second}}(\Pi_jZ\Pi_j)
 \label{eq:standard-density-reduction}
\end{equation}
sends
\(|\sqrt D\rangle\langle\sqrt D|\) to \(D\).
The standard unitary \(U_gx=\gamma_g(x)\) sends
\(\sqrt{D_i}\) to \(\sqrt{\gamma_g(D_i)}\).
The fixed replacement processor
\begin{equation}
 \widehat{\mathcal P}
 =\mathcal P\circ((\pi_*\mathcal R)\otimes\id_{M_a})
 \label{eq:lifted-processor}
\end{equation}
therefore gives the same observations, in dimension at most \(n^2\).
For a torus, the faithful block representation already has a
genuine action by \cref{cor:memory-preserving}.

For a fixed causal type, an informationally complete tester can
prepare a maximally entangled state at each successive input and
retain every reference and output until its final measurement.
Its output state is the normalized top Choi matrix.
Finitely many final effects therefore determine all Choi entries.
Apply the same reduction to these program observations, then
insert \(\pi_*\mathcal R_0\) or \(\pi_*\mathcal R\) before the first
round of the original causal processor.
This is CPTP preprocessing of its program input. It preserves
all causal equations and every selected Choi entry, hence the
whole process. Classical instrument flags are retained among
the output blocks.
\end{proof}

The map \(\pi_*\) is an explicit positive lift from a UCP projection.
An abstract completely positive quotient need not admit such a
lift through a specified presentation
\cite[Example 9]{MonrasWinter}.
The interface here puts the external data after the control word.
Interactions with data during that word require a specified
larger causal model.

\subsection{Conditional processes and word-dependent success}

The compact reduction can preserve a conditional process even when the
hidden success probability does not descend to the observable group.
The successful Choi matrix and its normalizing scalar must be averaged
together.

\begin{proposition}[Conditional causal reduction]
\label{prop:conditional-causal}
Let a fixed measuring comb receive an \(n\)-dimensional program before
its first external input. Its program preparations are \(\rho_i\),
and its word controls are fixed CPTP maps \(T_a\).
Suppose its successful Choi matrix after word \(w\) is
\begin{equation}
 A[T_w(\rho_i)]=s_{i,w}R_i(k_w),\qquad s_{i,w}\geq s_0>0,
 \label{eq:conditional-word-choi}
\end{equation}
where \(R_i(g)\) are continuous deterministic comb families on a
compact metrizable group \(K\), and the positive-word control image
is dense. Thus \(s_{i,w}\) is independent of the external tester.

There is a genuine continuous unitary \(K\)-program of dimension at
most \(n^2\), with a fixed measuring-comb processor, whose successful
Choi matrices are
\begin{equation}
 A_i(g)=s_i(g)R_i(g),\qquad s_i(g)\geq s_0.
 \label{eq:conditional-descended-choi}
\end{equation}
Each \(A_i\) is a matrix Hermitian sum of squares in
\(\mathcal R(K)\), and \(s_i\in\mathcal R(K)\).
Unitary word controls suffice in dimension at most \(n\);
for a connected torus they can be a genuine action in that dimension.
\end{proposition}

\begin{proof}
For a program state \(\rho\), contraction of the fixed successful
Choi matrix defines the linear function \(A[\rho]\).
Choose a normalized deterministic tester \(\ell_0\), and set
\(s[\rho]=\ell_0(A[\rho])\).
Equation \eqref{eq:conditional-word-choi} becomes the matrix identity
\begin{equation}
 A[T_w(\rho_i)]
 =s[T_w(\rho_i)]R_i(k_w),\qquad
 s[T_w(\rho_i)]\geq s_0.
 \label{eq:closed-ratio-identities}
\end{equation}
Retain its finitely many real and imaginary entries in the joint
compact semigroup. These identities and inequalities are closed,
so they hold throughout that semigroup and its minimum-rank group
corner.

Construct \(B,\gamma,\pi=Q_NP^*\) as in
\cref{thm:unitary-reduction,prop:terminal-lift}.
For a lift of \(g\), every point in its hidden-kernel coset has the
same \(R_i(g)\). Hence averaging
\eqref{eq:closed-ratio-identities} over that kernel gives
\begin{equation}
 \overline A_i(g)=\overline s_i(g)R_i(g),\qquad
 \overline s_i(g)\geq s_0.
 \label{eq:kernel-ratio-average}
\end{equation}
Use the CPTP preprocessing
\(\pi_*\mathcal R\) from \eqref{eq:lifted-processor} before the
first round of the original measuring comb.
Its successful Choi matrix remains positive, and the sum of its
success and failure branches remains deterministic. The same
kernel-average calculation identifies its successful contraction
with \(\overline A_i(g)\). This is a positive realization of the
entire process, including its quantum inputs.

Its finite unitary program has the form \(U_g\sigma_iU_g^*\).
Factor the fixed positive successful Choi matrix and decompose
\(\sigma_i\) into rank-one terms. Contracting the program index
expresses \(\overline A_i(g)\) as a sum of outer products of
representative-function columns. The scalar
\(\overline s_i=\ell_0(\overline A_i)\) is representative as well.
Finally use the block-diagonal preprocessing
\(\pi_*\mathcal R_0\) and \cref{cor:memory-preserving} for the two
dimension-\(n\) conclusions.
\end{proof}

The successful Choi contraction was used as a linear map in this
argument. Complete positivity comes from the explicit program
preprocessing followed by the original measuring comb.
The reduction preserves conditional responses and the uniform lower
success bound; a success profile that depended on the full word can
change when it is averaged.

\section{Realization from sums of squares}
\label{sec:sos}

The inverse correction in \cref{thm:positive} uses a margin on
every positive block. A different compression uses one strictly
positive outcome to normalize all the other outcomes at once.
It gives a criterion in terms of Hermitian sums of
squares and, by appending a failure outcome, to a heralded
criterion without a strict margin on the original outcomes.

\subsection{Representative functions and a dimension ratio}

Fix \(K\subset O(r)\), and retain the polynomial spaces
\(\HH_N\subset L^2(K)\) from \cref{sec:quantization}.
Their union is \(\mathcal R(K)\). Indeed, this union is a unital
self-adjoint algebra that separates points, so the
Stone--Weierstrass theorem makes it dense in \(C(K)\).
It is invariant under both translations and is a union of
finite-dimensional coefficient spaces. If an irreducible
coefficient space were absent, all its coefficients would be
orthogonal to this dense algebra. Thus every irreducible
coefficient space, and hence every representative function,
occurs at a finite degree.

Let \(D_N=\dim\HH_N\). For \(g\in K\), define the evaluation
vector \(e_{g,N}\) by
\(\ip{e_{g,N}}{f}=f(g)\), with the inner product linear in its
second argument. Translation and the integrated diagonal
reproducing kernel give
\begin{equation}
 U_ge_{1,N}=e_{g,N},\qquad
 \norm{e_{g,N}}^2=D_N,\qquad
 \HH_N\HH_d\subset\HH_{N+d}.
 \label{eq:evaluation-vectors}
\end{equation}
For \(h\in\HH_d\), multiplication defines
\(M_h:\HH_N\to\HH_{N+d}\), and
\begin{equation}
 M_h^*e_{g,N+d}=\overline{h(g)}\,e_{g,N}.
 \label{eq:multiplication-adjoint}
\end{equation}
When a projection \(P_N\) is displayed, \(M_h\) denotes the full
multiplication operator on \(L^2(K)\), and the same identity reads
\(P_NM_h^*e_{g,N+d}=\overline{h(g)}e_{g,N}\).
For vector-valued \(h\), this holds entrywise:
\(P_NM_h^*(x\otimes e_{g,N+d})=h(g)^*x\otimes e_{g,N}\).
The dimension ratio below ensures that these multiplication maps
can be normalized to a POVM.

\begin{lemma}[Finite dimension ratio]
\label{lem:dimension-ratio}
Let \(s=r^2\), \(d\geq1\), and \(0<\eta<1\). Put
\begin{equation}
 A=\log\frac{4e(d+1)}{\eta},\qquad
 L=\left\lceil\frac{4sA}{\eta}\right\rceil.
 \label{eq:ratio-parameters}
\end{equation}
There is \(j\in\{0,\ldots,L-1\}\) such that, for \(N=jd\),
\begin{equation}
 \frac{D_{N+d}}{D_N}\leq e^\eta\leq\frac1{1-\eta},
 \qquad
 D_{N+d}\leq\binom{s+Ld}{s}.
 \label{eq:dimension-ratio}
\end{equation}
\end{lemma}

\begin{proof}
If all \(L\) successive ratios exceeded \(e^\eta\), then
\(D_{Ld}>e^{\eta L}\), since \(D_0=1\).
The polynomial dimension bound gives
\begin{align}
 \log D_{Ld}
 &\leq s\log\bigl(e(1+Ld/s)\bigr) \notag\\
 &\leq s\left[1+\log\frac{d+1}{\eta}
                   +\log(4A+1)\right]\leq2sA.
 \label{eq:ratio-growth}
\end{align}
Here \(L\leq4sA/\eta+1\), \(s\geq1\), and
\(4A+1\leq4e^A\) justify the last two bounds.
But \(\eta L\geq4sA\), a contradiction.
Finally, \(-\log(1-\eta)\geq\eta\), and \(N+d\leq Ld\).
\end{proof}

\Needspace{14\baselineskip}
\subsection{One strictly positive outcome}

\begin{theorem}[Realization with a positive outcome]
\label{thm:slack-sos}
Let \(p=(p_b)_{b\in B}\) be a finite probability vector in
\(\mathcal R(K)\). Suppose one outcome \(b_0\) satisfies
\(p_{b_0}(g)\geq\eta>0\) on \(K\).
The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(p\) has a finite-dimensional unitary realization.
\item Every \(p_b\), \(b\ne b_0\), is a finite Hermitian sum of
squares in \(\mathcal R(K)\).
\item For a finite dense control menu, the corresponding experiment
has a finite CPTP realization.
\end{enumerate}
If \(0<\eta<1\) and all factors belong to \(\HH_d\),
\(d\geq1\), dimension
\(\binom{r^2+Ld}{r^2}\), with \(L\) from
\eqref{eq:ratio-parameters}, suffices.
The assertion holds simultaneously for finite preparation and
readout menus, with a direct-sum factor of \(|I|\) in the dimension.
A different strictly positive outcome may be chosen in each
preparation/readout block.
\end{theorem}

\begin{proof}
Necessity of (ii) from (i) follows from
\eqref{eq:matrix-coefficient-sos}. A unitary realization is a
CPTP realization, while (iii) implies (i) by
\cref{thm:unitary-reduction}.

Suppose (ii) holds, and choose
\begin{equation}
 p_b=\sum_\ell|h_{b\ell}|^2,\qquad h_{b\ell}\in\HH_d
 \quad(b\ne b_0).
 \label{eq:slack-factors}
\end{equation}
Let \(N\) be as in \cref{lem:dimension-ratio} and put
\(R=D_{N+d}/D_N\). On \(\HH_{N+d}\), define
\begin{equation}
 E_b=R\sum_\ell M_{h_{b\ell}}P_NM_{h_{b\ell}}^*
 \quad(b\ne b_0).
 \label{eq:sos-effects}
\end{equation}
These operators are positive. Regarding multiplication on the
whole \(L^2(K)\) space and compressing to \(\HH_{N+d}\), one has
\begin{align}
 \sum_{b\ne b_0}E_b
 &\preceq
 R P_{N+d}M_{\sum_{b\ne b_0}p_b}P_{N+d} \notag\\
 &\preceq R(1-\eta)I\preceq I.
 \label{eq:sos-normalization}
\end{align}
Thus \(E_{b_0}=I-\sum_{b\ne b_0}E_b\) completes a POVM.
For \(\psi_g=e_{g,N+d}/\sqrt{D_{N+d}}\),
\eqref{eq:multiplication-adjoint} gives
\begin{equation}
 \ip{\psi_g}{E_b\psi_g}
 =\frac{R D_N}{D_{N+d}}\sum_\ell|h_{b\ell}(g)|^2
 =p_b(g).
 \label{eq:sos-evaluation}
\end{equation}
Normalization gives the remaining outcome.
Equation \eqref{eq:evaluation-vectors} makes this one genuine
unitary orbit.

For finitely many preparations and readouts, choose a common
degree and margin, use the same \(N\), and take one direct-sum
block per preparation. Readout settings do not increase the
carrier dimension. Constant factors use the one-dimensional
space \(\HH_0\); if \(\eta=1\), all other outcomes vanish and
one dimension also suffices.
\end{proof}

The resource parameter \(d\) is the degree of the chosen
sum-of-squares factors.

\Needspace{13\baselineskip}
\subsection{Scalar heralding}

\begin{theorem}[Constant-success scalar realization]
\label{thm:herald-sos}
Let \(p=(p_b)_{b\in B}\) be a probability vector in
\(\mathcal R(K)\). The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every outcome \(p_b\) is a finite Hermitian sum of squares.
\item For every \(c\in(0,1)\), a finite unitary realization has
outcomes \(B\cup\{\mathrm{fail}\}\) with probabilities
\begin{equation}
 (cp_b(g))_{b\in B},\qquad 1-c.
 \label{eq:constant-heralding}
\end{equation}
\item Such a finite realization exists for one positive constant
success probability \(c\leq1\).
\end{enumerate}
The realizations in \textup{(ii)} may be taken in the dimension
of \cref{thm:slack-sos} with \(\eta=1-c\).
Arbitrary finite CPTP controls in \textup{(iii)} give the same
criterion.
\end{theorem}

\begin{proof}
For (i) implies (ii), append the failure outcome \(1-c\) and
apply \cref{thm:slack-sos} with factors
\(\sqrt c\,h_{b\ell}\). Assertion (ii) implies (iii).
For the converse, the unitary reduction and
\eqref{eq:matrix-coefficient-sos} express \(cp_b\) as a sum of
squared representative functions. Dividing their factors by
\(\sqrt c\) proves (i).
\end{proof}

The success probability can approach one while remaining
independent of the control parameter.
Theorem~\ref{thm:uniform-heralding} permits word-dependent hidden
success and characterizes that setting by a positive denominator.

\subsection{Matrix sums of squares and heralded channels}

In the column convention introduced above, a matrix Hermitian
sum of squares has the form
\begin{equation}
 J(g)=\sum_\ell h_\ell(g)h_\ell(g)^*,
 \qquad h_\ell\in\mathcal R(K)^s.
 \label{eq:matrix-sos}
\end{equation}
The columns may equivalently be grouped into a finite polynomial
matrix factor.

\begin{theorem}[Constant-success channel programming]
\label{thm:channel-sos}
Let \(\Phi_g:M_a\to M_b\) be a CPTP family whose output-first
Choi entries belong to \(\mathcal R(K)\). The following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(J_{\Phi_g}\) is a finite matrix Hermitian sum of squares.
\item For every \(c\in(0,1)\), there are a finite unitary program
orbit \(\pi_g\) and a fixed quantum processor with a success branch
such that
\begin{equation}
 \mathcal P_{\mathrm{succ}}(\pi_g\otimes X)
     =c\Phi_g(X)
 \quad(g\in K,\ X\in M_a).
 \label{eq:heralded-channel}
\end{equation}
Its failure branch completes a CPTP processor.
\item Such a processor exists for one constant \(c>0\).
\end{enumerate}
The success probability is \(c\) for every data input, including
inputs entangled with a reference system. If the factor entries
in \textup{(i)} lie in \(\HH_d\), the program dimension is
bounded as in \cref{thm:slack-sos}, with \(\eta=1-c\).
The equivalence remains valid for arbitrary finite CPTP controls
on the program before the data arrive, paired with a finite
control menu whose positive-word image is dense in \(K\), as in
\cref{prop:terminal-lift}. It also holds for complete instruments
with their outcome blocks retained.
\end{theorem}

\begin{proof}
Assume (i), write \(J(g)=\sum_\ell h_\ell(g)h_\ell(g)^*\),
and choose \(N\) from \cref{lem:dimension-ratio} so that
\(R=D_{N+d}/D_N\leq1/c\).
The vector-valued multiplication maps give
\begin{equation}
 M_{h_\ell}:\HH_N\longrightarrow\HH_{N+d}\otimes\C^{ba},
 \qquad Q=R\sum_\ell M_{h_\ell}P_NM_{h_\ell}^*\succeq0.
 \label{eq:matrix-sos-lift}
\end{equation}
As in \eqref{eq:sos-normalization},
\begin{equation}
 Q\preceq R(P_{N+d}\otimes I_{ba})
                      M_J(P_{N+d}\otimes I_{ba}).
 \label{eq:matrix-multiplication-bound}
\end{equation}
The Choi normalization \(\Tr_{\out}J=I_a\) implies
\begin{equation}
 \Tr_{\out}Q\preceq R I_{D_{N+d}}\otimes I_a.
 \label{eq:success-partial-trace}
\end{equation}
After reordering output \(\otimes\) (program \(\otimes\) input),
\(cQ\) is the Choi matrix of a trace-nonincreasing CP map.
Its trace deficit
\begin{equation}
 B_0=I_{D_{N+d}}\otimes I_a-c\Tr_{\out}Q\succeq0
 \label{eq:failure-deficit}
\end{equation}
is completed by a distinct failure output with Choi block
\(|0\rangle\langle0|\otimes B_0\).
The sum of the two branches is trace preserving.

Use the conjugated evaluation program
\(\overline{e_{g,N+d}}/\sqrt{D_{N+d}}\).
Equation \eqref{eq:multiplication-adjoint}, entrywise, contracts
\(Q\) to \(J(g)\), so the success channel is \(c\Phi_g\).
Its trace is \(c\Tr X\), which proves the input-independent
success probability and its ancillary version.

For necessity, write a unitary program as
\(\pi_g=V_g\sigma V_g^*\), with
\(\sigma=\sum_i v_iv_i^*\). If \(L_t\) are Kraus operators of
the fixed success processor, the data Kraus operators are
\begin{equation}
 K_{ti}(g)=L_t(V_gv_i\otimes I_a).
 \label{eq:program-kraus}
\end{equation}
Their entries are representative functions. Hence
\begin{equation}
 cJ_{\Phi_g}
 =\sum_{t,i}\vecop K_{ti}(g)\,
                \vecop K_{ti}(g)^*,
 \label{eq:choi-sos-necessity}
\end{equation}
with vectorization consistent with \eqref{eq:choi-convention}.
Division by \(c\) proves (i).

For initially arbitrary CPTP program controls, replace the failure
output, if necessary, by one fixed state with a failure flag.
Because success is \(c\Phi_g\), the resulting entire terminal
channel has the continuous form
\begin{equation}
 X\longmapsto c\Phi_g(X)\ \oplus\
               (1-c)\Tr(X)|0\rangle\langle0|.
 \label{eq:continuous-failure}
\end{equation}
Proposition~\ref{prop:terminal-lift} converts this program to a
unitary orbit while preserving its success channel. The preceding
necessity proof then applies.
For instruments, take the Choi direct sum over all original
outcomes. Factors can be chosen within their respective output
blocks, and the construction retains every branch with the same
factor \(c\).
\end{proof}

\subsection{Heralded realization of an entire causal process}

The multiplication inequality in
\eqref{eq:matrix-multiplication-bound} bounds the successful operator
by a deterministic programmed comb. A final flag then completes the
causal normalization.

\begin{lemma}[A positive decomposition of a deterministic comb]
\label{lem:final-flag}
Let \(T_n\) be a deterministic comb and let
\(0\preceq A\preceq T_n\). The pair \(A,T_n-A\) is the two-outcome
instrument of a physical causal process whose outcome is reported
at the final round.
\end{lemma}

\begin{proof}
Append a classical register \(F\) to the last output and put
\begin{equation}
 \widetilde T_n
 =A\otimes|1\rangle\langle1|_F
 +(T_n-A)\otimes|0\rangle\langle0|_F.
 \label{eq:flagged-comb}
\end{equation}
It is positive, and
\begin{equation}
 \Tr_{Y_nF}\widetilde T_n
 =\Tr_{Y_n}T_n=I_{X_n}\otimes T_{n-1}.
 \label{eq:flagged-causal-trace}
\end{equation}
All earlier causal equations are those of \(T_n\).
The deterministic-comb realization theorem gives a finite sequential
implementation; measuring \(F\) gives the stated instrument.
This is the construction of
\cite[Theorem 4]{ChiribellaEtAl}.
\end{proof}

\Needspace{12\baselineskip}
\begin{theorem}[Constant-success realization of causal families]
\label{thm:comb-sos}
Let \(R_n(g)\) be a deterministic comb family of one fixed finite
causal type on \(K\subset O(r)\), with top Choi entries in
\(\mathcal R(K)\). The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(R_n\) is a finite matrix Hermitian sum of squares.
\item For every \(0<c<1\), a finite unitary \(K\)-program and one
fixed measuring comb realize \(cR_n(g)\) as their success branch.
The program arrives before the first round and the flag appears
at the last round.
\item Such a realization exists for one constant \(c>0\).
\end{enumerate}
Success has probability \(c\) under every normalized compatible
tester, including arbitrary reference systems.
The conditional process is \(R_n(g)\).
Initially arbitrary finite CPTP program controls are also permitted,
with dense positive-word image and with the data arriving after the
control word.

For factors in \(\HH_d\), \(d\geq1\), put \(s=r^2\) and
\begin{equation}
 L=\left\lceil\frac{4s}{1-c}
       \log\frac{4e(d+1)}{1-c}\right\rceil .
 \label{eq:comb-herald-resource}
\end{equation}
A program of dimension at most \(\binom{s+Ld}{s}\) suffices.
\end{theorem}

\begin{proof}
Write \(R_n=\sum_\ell h_\ell h_\ell^*\). Choose \(N=jd\) from
\cref{lem:dimension-ratio}, with
\begin{equation}
 \lambda_N=\frac{D_{N+d}}{D_N}\leq\frac1c.
 \label{eq:comb-ratio}
\end{equation}
Let \(Q(f)=P_{N+d}M_fP_{N+d}\), and compress every deterministic
prefix:
\begin{equation}
 T_j=(\id\otimes Q)(R_j),\qquad T_0=I_{\HH_{N+d}}.
 \label{eq:herald-deterministic-prefix}
\end{equation}
As in \cref{sec:processes}, the program is an extra first-round
input. In particular
\(\Tr_{Y_1}T_1=I_{X_1}\otimes I_{\HH_{N+d}}\);
later equations retain \(T_{j-1}\) with its program factor.
Thus \(T_n\) is a deterministic programmed comb.

Vector multiplication gives
\begin{align}
 A_N&=\lambda_N\sum_\ell M_{h_\ell}P_NM_{h_\ell}^*
       \succeq0, \label{eq:herald-sos-top}\\
 A_N&\preceq
 \lambda_N P_{N+d}M_{R_n}P_{N+d}
 =\lambda_N T_n. \label{eq:herald-domination}
\end{align}
Consequently \(0\preceq cA_N\preceq T_n\), so
\cref{lem:final-flag} gives the required physical measuring comb.
For \(\psi_g=e_{g,N+d}/\sqrt{D_{N+d}}\),
\begin{equation}
 (\id\otimes\langle\psi_g|)A_N
       (\id\otimes|\psi_g\rangle)=R_n(g).
 \label{eq:herald-symbol}
\end{equation}
Feed the conjugated vector state
\(|\overline{\psi_g}\rangle\langle\overline{\psi_g}|\);
the input transpose in Choi contraction gives
\eqref{eq:herald-symbol}. The success branch is \(cR_n(g)\).
A normalized deterministic tester evaluates \(R_n(g)\) to 1,
and each of its outcomes is evaluated linearly. This proves the
success probability and conditional equality for all such tests.

For necessity, factor the fixed positive successful Choi matrix
and contract its program index with the finite unitary orbit.
Decomposing a mixed program into rank-one terms yields columns
in \(\mathcal R(K)\) whose outer products sum to \(cR_n(g)\).
Divide the columns by \(\sqrt c\).
For arbitrary CPTP word controls,
\cref{prop:conditional-causal} gives that same matrix SOS, with
success still equal to the original constant \(c\).
The resource bound is \cref{lem:dimension-ratio}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[thick,inkblue,fill=blue!3] (0,-1) rectangle (2.2,1);
\node at (1.1,0) {\(T_n\)};
\node[smallmath] at (1.1,-1.55) {\(0\preceq cA_N\preceq T_n\)};
\draw[arr] (2.45,0) -- node[above,smallmath,text width=2.3cm]
 {append final flag \(F\)} (5.1,0);
\draw[thick,inkblue] (5.35,-1.5) rectangle (11.85,1.5);
\fill[green!9] (5.36,.01) rectangle (8.59,1.49);
\fill[blue!5] (8.61,-1.49) rectangle (11.84,-.01);
\draw[inkblue] (8.6,-1.5) -- (8.6,1.5);
\draw[inkblue] (5.35,0) -- (11.85,0);
\node at (6.97,.75) {\(cA_N\)};
\node at (10.22,-.75) {\(T_n-cA_N\)};
\node at (6.97,-.75) {\(0\)};
\node at (10.22,.75) {\(0\)};
\node[smallmath] at (8.6,1.9) {\(\widetilde T_n\succeq0\)};
\node[smallmath,text width=12.8cm] at (5.9,-2.65)
 {\(\displaystyle
 \Tr_{Y_nF}\widetilde T_n
 =\Tr_{Y_n}\!\left(cA_N+T_n-cA_N\right)
 =I_{X_n}\otimes T_{n-1}\)};
\node[smallmath,text width=12.8cm] at (5.9,-3.55)
 {\(\displaystyle
 \widetilde T_n[\overline{\psi_g}]_{\mathrm{succ}}
 =cR_n(g),\qquad
 \langle\text{normalized tester},\,cR_n(g)\rangle=c\)};
\end{tikzpicture}
\caption{The causal completion uses the whole positive complement
\(T_n-cA_N\). Tracing the final flag recovers the deterministic
prefix equation. The successful branch is allowed its own
probabilistic prefixes, while every compatible tester has the
same success probability \(c\).}
\label{fig:heralded-comb}
\end{figure}
\FloatBarrier

\subsection{Uniform heralding and a positive denominator}

Theorem~\ref{thm:uniform-heralding} permits a positive representative
denominator. Its sufficiency proof amplifies a single programmed
process algebraically, while preserving the external data.

\begin{proof}[Proof of \cref{thm:uniform-heralding}]
Proposition~\ref{prop:conditional-causal} proves (i)\(\Rightarrow\)(ii),
and (iii)\(\Rightarrow\)(i) is immediate.
Assume (ii), and put \(A=sR_n\). We may take \(0<\varepsilon<1\).
Choose
\(H>\max_Ks\), let \(\ell=\min_Ks>0\), and set
\begin{equation}
 q=1-s/H,\qquad
 t_m(s)=\frac1H\sum_{j=0}^{m-1}q^j,\qquad
 s_m=st_m(s)=1-q^m.
 \label{eq:herald-amplification}
\end{equation}
The binary vector \((q,1-q)\) is strictly positive and has finite
coefficient support. Choose a faithful finite orthogonal representation
whose coefficient space contains \(q\). Its realization from
\cref{cor:scalar}, followed by
\eqref{eq:matrix-coefficient-sos}, expresses \(q\) as a scalar
Hermitian sum of squares. Products and finite sums of scalar
Hermitian squares remain sums of squares. Therefore
\begin{equation}
 A_m=t_m(s)A=s_mR_n
 \quad\text{is a matrix Hermitian sum of squares},
 \qquad
 1-(1-\ell/H)^m\leq s_m\leq1.
 \label{eq:amplified-numerator}
\end{equation}

Collect the finitely many factors of \(A_m\) in one \(\HH_d\).
Choose \(c<1\) and \(N\) with
\(D_{N+d}/D_N\leq1/c\).
Compress the continuous deterministic prefixes \(R_j\) by
\(Q(f)=P_{N+d}M_fP_{N+d}\), obtaining \(T_j\).
This compression is defined on \(C(K)\); finite coefficient
support of \(R_j\) is unnecessary.
The shifted-factor matrix \(B_m\) for \(A_m\) satisfies
\begin{equation}
 0\preceq cB_m
 \preceq c\frac{D_{N+d}}{D_N}P_{N+d}M_{A_m}P_{N+d}
 \preceq T_n.
 \label{eq:amplified-domination}
\end{equation}
Here \(A_m(g)\preceq R_n(g)\), by \eqref{eq:amplified-numerator}.
The final-flag construction gives success branch
\(cs_m(g)R_n(g)\) on the conjugated evaluation program.
Choose \(c\geq1-\varepsilon/2\) and
\((1-\ell/H)^m\leq\varepsilon/2\). Its success is at least
\((1-\varepsilon/2)^2\geq1-\varepsilon\), proving (iii).
\end{proof}

The success amplification changes the finite programmed process.
It uses one invocation with the original external data.
Its dimension is controlled by the factor degree of the amplified
numerator through \cref{lem:dimension-ratio}.
For finitely many preparation labels, direct sums retain the labels.
Their finitely many positive success functions can be multiplied to
give a common denominator: every other success factor is itself
a scalar SOS, so this multiplication preserves each matrix SOS.

\subsection{Program dimension on the circle}

The loss in the compression has a simple interpretation on the circle.
Multiplication by a polynomial of degree \(d\) needs \(d\) additional
Fourier modes. A single phase channel forces the same loss.

\begin{proposition}\label{prop:circle-memory}
For \(d\ge1\) and \(0<c<1\), the least program dimension that
suffices for every trigonometric causal family on \(\T\) of degree
at most \(d\), with success at least \(c\), is
\(\lceil d/(1-c)\rceil\). The upper bound has constant success.
It is attained already for the unitary channel
\(U_z=\operatorname{diag}(1,z,\ldots,z^d)\).
\end{proposition}

\begin{proof}
Write \(D=\lceil d/(1-c)\rceil\), \(N=D-d\) and
\(P_j=\operatorname{span}\{1,z,\ldots,z^{j-1}\}\).
Matrix Fej\'er--Riesz factorization, applied to the transpose and
then transposed back, writes the top Choi matrix as
\(R_n=\sum_\ell h_\ell h_\ell^*\) with polynomial columns of degree
at most \(d\) \cite[Theorem~2.1]{DritschelRovnyak}.
In \eqref{eq:herald-deterministic-prefix}--\eqref{eq:herald-symbol}
use \(P_N\subset P_D\). Since \(h_\ell P_N\subset P_D\) entrywise
and \(cD/N\le1\), the resulting program has the required success.

Conversely, \cref{prop:conditional-causal} reduces word controls
to an orbit of the same or smaller dimension on \(\T\). First take
a pure program \(\psi_z=\sum_k z^k w_k\) in dimension \(m\), with
orthogonal weight vectors. Put \(\lambda_k=\|w_k\|^2\).
A Stinespring contraction for the success branch satisfies
\[
 V(\psi_z\otimes|j\rangle)=z^j|j\rangle\otimes\sum_k z^k a_k
 \qquad(0\le j\le d).
\]
The environment vector is common to all \(j\) because the Choi
matrix has rank one. The formula at \(j=0\) makes it a Laurent
polynomial. Comparing coefficients gives
\(\|a_k\|^2\le\min_{0\le j\le d}\lambda_{k+j}\).
A set of \(u\) integers contains at most \((u-d)_+\) intervals
of \(d+1\) consecutive integers, by splitting into consecutive runs.
Writing \(u_t=\#\{k:\lambda_k>t\}\le m\), Parseval gives
\[
 \int_{\T}s(z)\,dz
 =\sum_k\|a_k\|^2
 \le\int_0^\infty(u_t-d)_+\,dt
 \le(1-d/m)_+\int_0^\infty u_t\,dt=(1-d/m)_+ .
\]
For a mixed preparation every pure summand has successful Choi
matrix on the same line by positivity. Averaging gives the same
bound. Thus \(c\le1-d/m\), as required.
\end{proof}

\subsection{Normalized finite measurements on the circle}

For a scalar probability vector one can also remove the failure
outcome. At a zero of a probability the effect must kill the orbit
vector. Higher order zeros force it to kill successive derivatives
as well. We first choose the orbit to satisfy these conditions,
then determine the effect on the remaining space.

\begin{proposition}\label{prop:circle-measurement}
Every finite vector of nonnegative trigonometric polynomials on
\(\T\) summing to one is realized by a finite unitary circle orbit
and a single POVM.
\end{proposition}

\begin{proof}
We split a polynomial vector \(v=g v_0\) of squared norm \(a+b\)
into branches of squared norms \(a,b\), for nonnegative Laurent
polynomials \(a,b\). Assume the roots of \(g\) lie on the circle
and the components of \(v_0\) are coprime. We start at \(v=1\)
and require these properties on both nonzero branches. We may
ignore a branch of identically zero norm. At the roots of \(g\)
both \(a,b\) vanish to at least the order of \(|g|^2\), so
\[
 a_0=a/|g|^2,\quad b_0=b/|g|^2,\quad h=v_0^*v_0=a_0+b_0>0
\]
are Laurent polynomials on the circle. Put \(p=a_0/h\).
For each angle \(\gamma\) where \(p\) is \(i=0\) or \(1\), let
\(2r_\gamma\) be the order of \(p-i\). These sets are finite.

Choose a finitely supported probability law \(\kappa\) on the
nonnegative integers whose characteristic function \(K\) vanishes
to order at least \(r_\alpha+r_\beta\) at all differences of
opposite endpoints. For each nonzero difference \(\delta\), finitely
many powers of \(e^{i\delta}\) have zero in their convex hull,
by periodicity or density. Convolve the resulting laws with the
required multiplicities and shift the least frequency to zero.
For large even \(N\), the coefficients
\(\lambda=\kappa*\operatorname{Bin}(N,1/2)\) are positive on
their whole interval \(0,\ldots,L\). Put
\(\psi(z)=(\sqrt{\lambda_k}z^k)_{k=0}^L\).
Let \(V_i\) span the derivatives of this orbit of orders below
\(r_\gamma\) at endpoints of type \(i\). Differentiating the
characteristic function gives \(V_0\perp V_1\).
Write \(L_i=\|\operatorname{proj}_{V_i}\psi\|^2\).

We claim that \(p-L_1\) and \(1-p-L_0\) are positive away from the
endpoints and have positive leading coefficients of order
\(2r_\gamma\) there. To see the uniform estimate near a point of
type one, centre the frequencies and divide the \(j\)th derivative
by \(N^{j/2}\). For an angular displacement \(t/\sqrt N\) the
centred inner product is
\[
 K(t/\sqrt N)\cos(t/(2\sqrt N))^N\longrightarrow e^{-t^2/8}
\]
with all fixed derivatives on compact intervals. The Gram matrices
of the normalized derivatives therefore tend to the moment matrices
of a Gaussian of variance \(1/4\), with exponentially small entries
between different endpoints. Their inverses are uniformly bounded.
Projection at an endpoint of half-order \(r\) tends, in \(C^{2r}\)
on bounded intervals, to the squared norm of the projection of
\(e^{itX}\) on polynomials of degree below \(r\) for
\(X\sim\mathcal N(0,1/4)\). By the Hermite expansion this is
\[
 e^{-t^2/4}\sum_{j<r}\frac{(t^2/4)^j}{j!}.
\]
The deficit divided by \(t^{2r}\) has strictly positive limit at
zero. The finite deficits vanish to order at least \(2r\), so
Taylor's integral formula gives uniform convergence after division.
Thus \(1-L_1(\gamma+\delta)\ge c_T N^r\delta^{2r}\) for
\(|\delta|\le T/\sqrt N\), which dominates \(1-p\).
For \(T\le|t|\le\eta\sqrt N\) with small fixed \(\eta\), the
derivatives of the centred inner product up to any fixed order
\(j\) are bounded by \(C_j(1+|t|)^j e^{-t^2/8}\), by differentiating
\(N\log\cos(t/(2\sqrt N))\). Hence \(L_1<1/2<p\) there for large
\(T,N\). At a zero of \(p\), mixed orthogonality and exponential
decay of the derivatives give \(L_1(\gamma+\delta)=o(1)\delta^{2r}\)
uniformly on a fixed neighbourhood. Off these neighbourhoods
\(L_1\) tends uniformly to zero. Interchanging the two types proves
the claim.

Project \(\psi\) onto the orthogonal complement of both spaces and
write the result as \(f\chi\), where
\(f=\prod_\gamma(z-e^{i\gamma})^{r_\gamma}\).
The coordinates before division span exactly the degree-at-most-\(L\)
polynomials vanishing to the specified orders, since all weights
are positive. Thus the coordinates of \(\chi\) are coprime.
Put \(w=v_0\otimes\chi\). Then
\[
 A=\frac{a_0-hL_1}{|f|^2},\qquad
 B=\frac{b_0-hL_0}{|f|^2},\qquad A+B=w^*w .
\]
The two quotients are strictly positive Laurent polynomials by
the vanishing orders. Choose a Laurent column \(u\) with \(u^*w=1\)
by B\'ezout. For a real trigonometric polynomial \(b_*\) sufficiently
close to \(A/(A+B)\),
\[
 F=b_* I+(A-b_*w^*w)uu^*
 \quad\text{satisfies}\quad 0\prec F\prec I,\qquad w^*Fw=A .
\]
To realize \(F\) by a fixed strict effect, divide its Fourier
coefficients of index \(j\) by \(1-|j|/M\) and compress multiplication
to \(P_M\) for sufficiently large \(M\). The corrected symbol
converges uniformly to \(F\). Evaluation on the normalized flat
orbit \((z^{-k}/\sqrt M)_{k=0}^{M-1}\) cancels the divisors.
A common character shift makes the orbit polynomial.

Extend the effect by zero on the \(V_0\) block and by the identity
on \(V_1\), with all other factors untouched. Its expectation on
\(v\) tensored with the two auxiliary orbits is
\(|g|^2(hL_1+|f|^2 A)=a\). Take the positive square roots of this
effect and its complement as the two branch operators. The first
kernel is precisely the \(V_0\) block, and the second is the
\(V_1\) block. The same polynomial-span argument for each block
separately shows that the only new common roots are its circle
endpoints, with the stated half-orders. This proves the induction.
Splitting off successive outcomes and preparing all auxiliary
orbits at the beginning gives one finite orbit. The branch
operators compose to a single normalized POVM.
\end{proof}

\section{The dimension threshold for heralded realization}
\label{sec:dimension-threshold}

The causal criterion reduces the universal realization question to
matrix positivity in \(\mathcal R(K)\).
In dimension two, positivity gives a factorization at the boundary.
Three independent local directions admit a non-SOS Taylor form.

\subsection{Matrix factorization and finite components}

We use the following precise form of the bivariate factorization
theorem of Dritschel, Klep, McCullough and Vol\v{c}i\v{c}
\cite[Theorem 1.1 and Corollary 4.1]{DritschelKlepMcCulloughVolcic}:
if a finite Hermitian matrix Laurent polynomial \(A(z,w)\) is
positive semidefinite on \(\T^2\), then
\begin{equation}
 A(z,w)=B(z,w)^*B(z,w)
 \label{eq:bivariate-factorization}
\end{equation}
for a finite rectangular polynomial matrix \(B\).
This includes singular positive matrices. The columns of \(B^*\)
give the column convention \eqref{eq:matrix-sos}; their entries are
representative functions because that algebra is closed under
complex conjugation.
The one-variable assertion follows by using a polynomial independent
of \(w\). Their corrected proof imposes no factor-degree bound.
Accordingly, \cref{eq:comb-herald-resource} is a bound in terms of the chosen factor degree.

\Needspace{8\baselineskip}
\begin{lemma}[Extending coefficients across finite components]
\label{lem:finite-components}
Let \(L\) be a closed finite-index subgroup of a compact group \(K\).
A representative function on \(L\), translated to any coset and
extended by zero elsewhere, belongs to \(\mathcal R(K)\).
Consequently, if every positive matrix over \(\mathcal R(L)\) is a
matrix Hermitian sum of squares, the same is true over
\(\mathcal R(K)\).
\end{lemma}

\begin{proof}
Choose left-coset representatives \(s_c\), with \(s_e=1\).
For a unitary representation \(\sigma\) of \(L\), its induced
representation acts on the finite direct sum
\(\bigoplus_c H_\sigma\) by
\begin{equation}
 U_g(e_c\otimes v)
 =e_{gc}\otimes\sigma(s_{gc}^{-1}gs_c)v.
 \label{eq:finite-induced-representation}
\end{equation}
The cocycle identity gives \(U_gU_h=U_{gh}\); the block permutation
and the unitary matrices make \(U_g\) unitary. Continuity holds
on each open coset.
For \(h(\ell)=\ip{u}{\sigma(\ell)v}\), the coefficient between
\(e_e\otimes v\) and \(e_c\otimes u\) is zero outside \(s_cL\)
and equals \(h(s_c^{-1}g)\) on that coset.
Finite linear combinations prove the first assertion.
For the second, restrict a positive matrix family to each coset,
factor it there, and extend its columns by zero. Their finite sum
is the required factorization on \(K\).
\end{proof}

The cocycle in \eqref{eq:finite-induced-representation} applies to
every finite-index subgroup. For \(L=K^\circ\), it retains the
component extension even when \(K\to K/K^\circ\) has no splitting.

\subsection{A local obstruction in three directions}

\begin{lemma}[The Motzkin form]
\label{lem:motzkin}
The form
\begin{equation}
 M(x,y,z)=x^4y^2+x^2y^4+z^6-3x^2y^2z^2
 \label{eq:motzkin}
\end{equation}
is nonnegative and is not a sum of squares of real cubic forms.
\end{lemma}

\begin{proof}
AM--GM applied to \(x^4y^2,x^2y^4,z^6\) proves nonnegativity.
Suppose \(M=z_3^TQz_3\), with \(Q\succeq0\) on the ten cubic
monomials. The zero coefficients of \(x^6,y^6\) make the diagonal
entries for \(x^3,y^3\) zero. A zero diagonal entry in a positive
semidefinite matrix makes its whole row and column zero.
The zero coefficients of \(x^4z^2,y^4z^2\) then eliminate
\(x^2z,y^2z\), and those of \(x^2z^4,y^2z^4\) eliminate
\(xz^2,yz^2\). The surviving monomials are
\begin{equation}
 x^2y,\qquad xy^2,\qquad xyz,\qquad z^3.
 \label{eq:surviving-cubics}
\end{equation}
Among their products, \(x^2y^2z^2\) can arise only from
\((xyz)^2\). Its coefficient would require
\(Q_{xyz,xyz}=-3\), contradicting positivity.
\end{proof}

\begin{proof}[Proof of \cref{thm:dimension-threshold}]
Suppose \(\dim K^\circ\leq2\). A compact Lie algebra has an
invariant positive inner product. The form
\(\ip{[x,y]}{z}\) is alternating in all three arguments, so it
vanishes in dimension at most two. The Lie algebra is abelian,
and the connected compact group is a torus:
\(K^\circ\cong\T^q\), \(q\in\{0,1,2\}\).
For \(q=0\), positive constant matrices have ordinary Gram
factorizations. For \(q=1,2\),
\eqref{eq:bivariate-factorization} factors every positive matrix
of representative functions. Lemma~\ref{lem:finite-components}
extends the assertion to \(K\).
Theorem~\ref{thm:comb-sos} now gives (ii), including every final
flag and ancillary test in its statement. A binary terminal
observation is a special case, so (ii) implies (iii).

For the converse, suppose \(\dim K^\circ\geq3\), and choose a
faithful orthogonal representation \(T\).
Its differential at the identity is injective; otherwise a
nontrivial one-parameter subgroup would be in its kernel.
The differentials of its real matrix coordinates therefore span
\(T_1^*K\). Choose real representative functions
\(f_1,f_2,f_3\), vanishing at 1, whose differentials
\(\ell_1,\ell_2,\ell_3\) are linearly independent.
Let
\begin{equation}
 p(g)=\varepsilon M(f_1(g),f_2(g),f_3(g)),\qquad
 \varepsilon=
 \frac{1}{2\max_{g\in K}M(f_1(g),f_2(g),f_3(g))}.
 \label{eq:general-local-obstruction}
\end{equation}
The maximum is positive: the map \((f_1,f_2,f_3)\) is a
submersion at 1, and \(M\) is a nonzero nonnegative polynomial.
Thus \(p\in\mathcal R(K)\) and \(0\leq p\leq1/2\).
Its first nonzero homogeneous Taylor form at 1 is
\begin{equation}
 \varepsilon M(\ell_1,\ell_2,\ell_3).
 \label{eq:general-leading-motzkin}
\end{equation}
It is not an SOS: restrict a proposed decomposition to a
three-dimensional subspace on which the \(\ell_j\) form
coordinates, contradicting \cref{lem:motzkin}.

A uniformly successful finite CPTP word model for
\((p,1-p)\) would give, by
\cref{prop:word-heralding}, an analytic scalar SOS
\(a(g)=s(g)p(g)\) with \(s(1)>0\).
Its leading form would be \(s(1)\) times
\eqref{eq:general-leading-motzkin}, which remains non-SOS.
Corollary~\ref{cor:sos-necessity} gives a contradiction.
This proves the failure of (iii), including the stated positive
margin on the complementary outcome.
\end{proof}

\subsection{Rational responses and direction parameters}

The same factorization identifies all continuous families that
admit uniformly successful finite programs in dimensions at most two.

\begin{corollary}[Rational causal families in dimension at most two]
\label{cor:rational-process}
Let \(K\) be a compact matrix Lie group with
\(\dim K^\circ\leq2\), and let \(R_n(g)\) be a continuous
deterministic comb family of a fixed finite causal type.
With a fixed finite dense positive-word control menu, the following
conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The family has a finite uniformly successful CPTP word program.
\item There are \(h\in\mathcal R(K)\), real and strictly positive,
and \(A\in M_d(\mathcal R(K))\) such that
\begin{equation}
 R_n(g)=\frac{A(g)}{h(g)}.
 \label{eq:rational-process}
\end{equation}
\item For every \(\varepsilon>0\), a conditional realization
has a finite genuine unitary program and success at least
\(1-\varepsilon\).
\end{enumerate}
The success flag is final, and the claims hold against all
compatible testers and reference systems.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:uniform-heralding} gives
(i)\(\Rightarrow\)(ii) and (iii)\(\Rightarrow\)(i).
Under (ii), positivity of \(R_n(g)\) and \(h(g)>0\) imply
\(A(g)\succeq0\).
The factorization and finite-component argument above make \(A\)
a matrix Hermitian SOS. The same theorem gives (iii).
\end{proof}

A constant-success program forces \(R_n\) itself to have finite
coefficient support, by \cref{thm:comb-sos}.
The positive denominator in \eqref{eq:rational-process} allows
additional continuous families when success varies with the
control parameter.
For a connected torus, \cref{cor:memory-preserving} and
\cref{prop:conditional-causal} show that passage from CPTP word
controls to a genuine group program increases neither the program
dimension nor the required uniform lower success bound.

\begin{corollary}[Polynomial dependence on a direction]
\label{cor:sphere-process}
Let a deterministic comb family depend polynomially on a unit
vector \(v\in S^2\), with fixed finite data ports.
For every \(0<c<1\), it has a finite unitary \(SO(3)\)
program with constant success \(c\), reported at the final round.
The program states may depend only on \(v\), rather than on a
choice of a rotation taking \(e_3\) to \(v\).
\end{corollary}

\begin{proof}
The real affine sphere is nonsingular, irreducible, and compact.
The surface factorization theorem
\cite[Theorem 3.1 and Corollary 4.3]{DritschelKlepMcCulloughVolcic}
expresses the positive top Choi matrix as a matrix SOS in its
polynomial coordinates.
Pull these factors back along \(g\mapsto ge_3\).
They are representative functions on \(SO(3)\), so
\cref{thm:comb-sos} applies.
Let \(H\cong SO(2)\) stabilize \(e_3\).
Replace the initial program state \(\rho\) by
\(\int_HU_h\rho U_h^*\,dh\).
Its translate is independent of the representative of \(gH\).
Every original successful contraction on that coset is
\(cR_n(ge_3)\), so averaging preserves it, with the same dimension.
\end{proof}

\subsection{The threshold on compact homogeneous spaces}

Let \(K\) now be any compact Hausdorff group and \(H\) a closed
subgroup. Call a function on \(K/H\) representative if its pullback
belongs to \(\mathcal R(K)\). For a continuous finite-dimensional
unitary representation \(\pi\), set
\[
 L_\pi=\pi(K),\qquad J_\pi=\pi(H),\qquad
 d_\pi=\dim(L_\pi/J_\pi).
\]
These are ordinary dimensions of compact smooth manifolds.

\begin{theorem}[Homogeneous parameters]\label{thm:homogeneous}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(d_\pi\le2\) for every \(\pi\).
\item Every representative deterministic comb family on \(K/H\)
has, for each \(0<c<1\), a finite genuine unitary \(K\)-program
with states depending only on \(gH\) and constant final success \(c\).
\item Every representative binary distribution on \(K/H\)
admits a finite genuine program with success bounded away from zero.
\end{enumerate}
Under \textup{(i)}, a continuous family admits uniformly positive
success exactly when its top Choi matrix is a quotient of a
representative matrix by a strictly positive representative scalar
on \(K/H\). Success can then approach one uniformly.
For compact Lie \(K\), condition \textup{(i)} is just
\(\dim(K/H)\le2\), and in \textup{(iii)} one may allow arbitrary
CPTP word programs for a fixed dense positive-word menu.
\end{theorem}

\begin{proof}
A finite list of coefficients descends to one matrix quotient by
taking the direct sum of the defining representations. Write
\(L=L_\pi\) and \(J=J_\pi\). We show that a positive semidefinite
matrix on \(L\) with right \(J\)-invariant representative entries
is a matrix Hermitian sum of squares on \(L\).

By \cref{lem:finite-components} we may work separately on each
coset of \(G=L^\circ\). After left translation the entries on \(G\)
are invariant on the right under \(G\cap J\). The connected space
\(Y=G/(G\cap J)\) has dimension \(d_\pi\). Divide \(G\) by the kernel
of its action on \(Y\) to get a connected compact effective group
\(P\). Each entry descends to a representative function on \(P\):
averaging its defining representation over the normal kernel
projects onto the invariant subspace, which carries a representation
of \(P\).

Choose a \(P\)-invariant Riemannian metric on \(Y\) by averaging.
The stabilizer acts faithfully on one tangent space, since an
isometry fixing a point and its tangent vectors fixes all geodesics
from the point. Thus, for \(d=\dim Y\),
\[
 \dim P\le d+d(d-1)/2.
\]
If \(P\) is abelian, transitivity and effectiveness make its
stabilizer trivial. It is a torus of dimension at most two, so
\eqref{eq:bivariate-factorization} applies. Otherwise \(d=2\)
and \(\dim P=3\). The invariant alternating bracket form used in
the proof of \cref{thm:dimension-threshold} is then a nonzero volume
form. In an orthonormal basis the bracket is a multiple of the cross
product. Hence \(SU(2)\) covers \(P\). The preimage of a point
stabilizer contains a maximal circle, which contains the centre of
\(SU(2)\). Central elements fixing one point fix the entire orbit.
Effectiveness gives \(P=SO(3)\), and after conjugation the entries
are right invariant under rotations about \(e_3\).

Every representative function on \(SO(3)\) is polynomial in the
matrix entries. Indeed these polynomials separate points, are
closed under conjugation and are uniformly dense. Each belongs to a
finite sum of coefficient spaces. Orthogonal projection onto any
irreducible coefficient space preserves this algebra by averaging
translates, and its image is both dense and finite dimensional in
that space. Write the columns of a rotation as \(u,v,w\).
Averaging a polynomial over the right circle keeps precisely the
balanced monomials in \(u+iv,u-iv\). Each paired product has entries
of \(uu^t+vv^t=I-ww^t\) and \(vu^t-uv^t\), the matrix of cross
product by \(w\). Thus the averaged matrix is polynomial in \(w\).
The sphere factorization in \cref{cor:sphere-process} completes the
proof on the connected component, also for a disconnected stabilizer.
Pull back the factors and extend them by zero on the other components.

Now \cref{thm:comb-sos} on \(L\) yields the program. Pull it back
to \(K\) and average its initial state over \(H\), as in
\cref{cor:sphere-process}. This proves \textup{(ii)}, which implies
\textup{(iii)}. The same factorization for a positive numerator
and \cref{thm:uniform-heralding} prove sufficiency for quotients.
Conversely the successful Choi matrix of a genuine program is
linear in \(U_g\rho U_g^*\), and the success probability is its
contraction against any one normalized tester. Both are
representative. Averaging both over the right \(H\)-action
preserves their quotient and the positive lower bound.

Suppose next that \(d_\pi\ge3\). Choose three smooth real functions
on \(L/J\) with independent differentials at the base point.
Their lifts can be approximated in \(C^1\) by right \(J\)-invariant
representative functions. Indeed convolve on the left with a smooth
approximate identity, then approximate each kernel uniformly by a
representative function using Peter--Weyl. The derivatives may be
taken on the smooth input, and finite coefficient support follows by
moving the translate to the kernel. Subtract the values at the
identity. Formula \eqref{eq:general-local-obstruction} on \(L\)
now gives a right \(J\)-invariant binary obstruction.

For a putative genuine program with representation \(U\), pass to
the matrix group \((\pi\oplus U)(K)\). Its projection onto \(L\)
is a surjective Lie homomorphism with surjective differential.
The three linear forms therefore remain independent. The successful
first probability is an analytic sum of squares by
\eqref{eq:matrix-coefficient-sos}, yet its first term is a positive
multiple of the pulled-back Motzkin form. This contradicts
\cref{lem:motzkin}. When \(K\) is Lie, use a faithful \(\pi\).
All other quotient dimensions are at most \(\dim K/H\) by the
quotient submersion. The same obstruction excludes CPTP word
programs by \cref{prop:word-heralding}.
\end{proof}

For example, write \(SU(2)\) as the unit quaternions
\(a+bi+cj+dk\). The explicit pair
\[
 p=\tfrac12 M(b,c,d),\qquad 1-p
\]
satisfies \(0\le p\le1/2\), since the positive monomials in \(M\)
sum to at most \((b^2+c^2+d^2)^3\). The coordinates \(b,c,d\)
are local coordinates at \(1\), so the obstruction applies.
On \(SU(2)/U(1)\), every representative family admits every
constant success strictly between zero and one.

\section{A rational rank-\texorpdfstring{\(43\)}{43} boundary and its noise dependence}
\label{sec:boundary}

The interior realization theorem permits a discontinuity at zero noise.
We exhibit it in a reversible experiment with rational controls and
one binary readout. The local obstruction is a sextic polynomial;
the finite-dimensional upper bounds after noise come from the
same Fourier coefficients that determine predictive rank.

Let \(K=\T^3\), with \(g=(e^{i\theta_1},e^{i\theta_2},e^{i\theta_3})\),
and put
\begin{equation}
 u=\frac{1-\cos\theta_1}{2},\qquad
 v=\frac{1-\cos\theta_2}{2},\qquad
 w=\frac{1-\cos\theta_3}{2},\qquad
 p(g)=\frac12(u^2v+uv^2+w^3-3uvw).
 \label{eq:torus-probability}
\end{equation}
Preparation is the identity. Each of three controls multiplies
one coordinate by
\(\tau=(3+4i)/5\), and each inverse control is also available.
For \(0\leq\eta\leq1/2\), define
\begin{equation}
 p_\eta(g)=\eta+(1-2\eta)p(g).
 \label{eq:noise-family}
\end{equation}
The terminal distribution is \((p_\eta,1-p_\eta)\).

\begin{theorem}[A boundary obstruction and sharp noisy comparison]
\label{thm:boundary}
The experiment \eqref{eq:torus-probability} has a rational minimal
linear realization of predictive rank \(43\), dense reversible
controls, and probability range \([0,1]\).
It has no finite-dimensional CPTP realization.
It also has no finite heralded CPTP realization whose
success probabilities have a common positive lower bound over
all control words.

For every \(0<\eta<1/2\), the noisy experiment
\eqref{eq:noise-family} still has predictive rank \(43\) and
has a finite quantum realization. The least quantum
memory dimension tends to infinity as \(\eta\downarrow0\), while
the explicit upper bound
\begin{equation}
 D\leq t^3,\qquad
 t=\left\lceil
    \max\left\{6,\frac{27(1-2\eta)}{4\eta}\right\}
    \right\rceil
 \label{eq:noise-dimension}
\end{equation}
holds. For \(271/830\leq\eta\leq1/2\), dimension \(64\)
suffices by the explicit construction below.

For every \(0\leq\eta\leq1/2\), the optimal uniform error of
all finite classical simulators is
\begin{equation}
 \inf_{\text{finite classical simulators}}\ 
 \sup_w|\widehat p(w)-p_\eta(k_w)|
 =\frac12-\eta.
 \label{eq:noise-classical-error}
\end{equation}
In particular, at \(\eta=1/3\), a six-qubit realization
coexists with classical error at least \(1/6\) for every finite
number of classical states. At \(\eta=1/2\), the predictive rank
is one.
\end{theorem}

\subsection{Normalization, rational controls, and predictive rank}

\begin{proof}[Proof of \cref{thm:boundary}: normalization and rank]\leavevmode\par
Arithmetic--geometric mean applied to \(u^2v,uv^2,w^3\) gives
\(p\geq0\). For fixed \(u,v\in[0,1]\), the expression in
parentheses in \eqref{eq:torus-probability} is convex in \(w\).
Its endpoint values are
\begin{equation}
 uv(u+v)\leq2,\qquad
 1+uv(u+v-3)\leq1.
 \label{eq:torus-range}
\end{equation}
Thus \(p\leq1\). The points \((u,v,w)=(0,0,0)\) and
\((1,1,0)\) attain zero and one. Since the torus is connected,
\(p(K)=[0,1]\).

The element \(\tau\) has infinite order. Otherwise
\(\tau+\tau^{-1}=6/5\) would be a rational algebraic integer,
hence an integer. Its powers are dense in \(\T\), and the
three independent coordinate controls therefore generate a
dense subgroup of \(\T^3\).

Writing \(c_j=\cos\theta_j\), direct expansion gives
\begin{align}
 p={}&-\frac{c_1^2c_2}{16}+\frac{c_1^2}{16}
       -\frac{c_1c_2^2}{16}
       +\frac{3c_1c_2c_3}{16}+\frac{c_1c_2}{16} \notag\\
    &-\frac{3c_1c_3}{16}+\frac{c_2^2}{16}
       -\frac{3c_2c_3}{16}-\frac{c_3^3}{16}
       +\frac{3c_3^2}{16}.
 \label{eq:cosine-expansion}
\end{align}
Table~\ref{tab:fourier} lists the complete nonzero Fourier
support of \(p(g)=\sum_k\widehat p(k)g^k\).
Signs of every nonzero coordinate are independent. The listed
patterns, together with their indicated multiplicities, include
each coefficient once.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Absolute frequency pattern & Multiplicity &
\(\widehat p(k)\) & \(\alpha_k\) &
\(\displaystyle\sum_{\text{row}}|\widehat p(k)|(\alpha_k^{-1}-1)\)\\
\midrule
\((0,0,0)\) & 1 & \(5/32\) & \(1\) & \(0\)\\
\((1,0,0),(0,1,0)\) & 4 & \(-1/64\) & \(3/4\) & \(1/48\)\\
\((2,0,0),(0,2,0)\) & 4 & \(1/64\) & \(1/2\) & \(1/16\)\\
\((0,0,1)\) & 2 & \(-3/128\) & \(3/4\) & \(1/64\)\\
\((0,0,2)\) & 2 & \(3/64\) & \(1/2\) & \(3/32\)\\
\((0,0,3)\) & 2 & \(-1/128\) & \(1/4\) & \(3/64\)\\
\((1,1,0)\) & 4 & \(1/64\) & \(9/16\) & \(7/144\)\\
\((1,0,1),(0,1,1)\) & 8 & \(-3/64\) & \(9/16\) & \(7/24\)\\
\((2,1,0),(1,2,0)\) & 8 & \(-1/128\) & \(3/8\) & \(5/48\)\\
\((1,1,1)\) & 8 & \(3/128\) & \(27/64\) & \(37/144\)\\
\midrule
Total & \(43\) & \(\sum_k|\widehat p(k)|=9/8\) &
& \(271/288\)\\
\bottomrule
\end{tabular}
\caption{Fourier coefficients and the deconvolution cost for the
cube \(\{0,1,2,3\}^3\), where
\(\alpha_k=\prod_{j=1}^3(1-|k_j|/4)\).
The table proves both the support count and the coefficient
sum used in the \(64\)-dimensional realization.}
\label{tab:fourier}
\end{table}

Distinct torus characters are linearly independent. The span of
all translates of a Laurent polynomial is the span of precisely
the characters in its nonzero support: integration against a
character projects onto its component, and the finite-dimensional
translation span is closed. Dense word controls give the same
span. Here it has real dimension \(43\), comprising the constant
function and \(21\) conjugate pairs. The complementary outcome
adds no dimension because the constant is already present.
In a real cosine/sine basis every generator is a direct sum
of one constant block and \(21\) rotation blocks. The entries
of each block are real and imaginary parts of integer powers
of \(\tau\), hence rational. The preparation and readout
coefficients are rational as well. This proves the rank and
rationality assertions.
\end{proof}

\subsection{The local obstruction}

Use stereographic coordinates \(x,y,z\) at the identity:
\begin{equation}
 \cos\theta_j=\frac{1-x_j^2}{1+x_j^2},
 \qquad
 (u,v,w)=
 \left(\frac{x^2}{1+x^2},\frac{y^2}{1+y^2},
                         \frac{z^2}{1+z^2}\right).
 \label{eq:stereographic}
\end{equation}
The first nonzero homogeneous term of \(p\) is
\(\frac12M(x,y,z)\), where \(M\) is the Motzkin form
\eqref{eq:motzkin}. Lemma~\ref{lem:motzkin} gives its complete
Gram obstruction. Thus this rational model realizes the local
mechanism from \cref{thm:dimension-threshold} with an explicit
finite coefficient set.

\begin{proof}[Proof of \cref{thm:boundary}: nonrealizability]\leavevmode\par
If a finite CPTP simulator for \(p\) existed,
\cref{thm:unitary-reduction} would convert it to a
continuous finite unitary representation of \(\T^3\).
Corollary~\ref{cor:sos-necessity} would then make the leading
form \(M/2\), with \(M\) from \eqref{eq:motzkin}, a real sum of
squares, contradicting
\cref{lem:motzkin}. This proves the deterministic
nonrealizability assertion of \cref{thm:boundary}.
For a uniformly successful heralded simulator,
\cref{prop:word-heralding} gives an accepted analytic function
\(a(g)=s(g)p(g)\), with \(s(1)>0\). Its leading form is
\(s(1)M/2\), yielding the same contradiction.
Multiplying \(p\) by any positive constant also preserves this
obstruction.
\end{proof}

\subsection{Noise restoration and a six-qubit certificate}

\begin{proof}[Proof of \cref{thm:boundary}: positive noise and dimension]\leavevmode\par
For \(0<\eta<1/2\), both outcomes of
\eqref{eq:noise-family} are at least \(\eta\).
Corollary~\ref{cor:scalar} gives a finite quantum
realization. Every nonconstant Fourier coefficient is
multiplied by \(1-2\eta\ne0\); the constant remains nonzero.
Thus the predictive rank remains \(43\).
At \(\eta=1/2\), only the constant remains.

The following construction gives a much smaller bound for
this particular support. Let \(S=\{0,1,2,3\}^3\), so
\(D=64\), and put
\begin{equation}
 \alpha_k=\prod_{j=1}^3\left(1-\frac{|k_j|}{4}\right)
 \quad(k\in\supp\widehat p).
 \label{eq:fejer-multipliers}
\end{equation}
Define the Laurent polynomial \(h_\eta\) by
\begin{equation}
 \widehat h_\eta(0)=\eta+(1-2\eta)\widehat p(0),
 \qquad
 \widehat h_\eta(k)=
   \frac{(1-2\eta)\widehat p(k)}{\alpha_k}
 \quad(k\ne0).
 \label{eq:deconvolution}
\end{equation}
Table~\ref{tab:fourier} gives
\begin{equation}
 \sum_k|\widehat p(k)|(\alpha_k^{-1}-1)
   =\frac{271}{288}.
 \label{eq:exact-fejer-cost}
\end{equation}
Since \(p_\eta\in[\eta,1-\eta]\),
\begin{equation}
 \frac{830\eta-271}{288}
 \leq h_\eta(g)\leq
 1-\frac{830\eta-271}{288}.
 \label{eq:six-qubit-margin}
\end{equation}
For \(271/830\leq\eta\leq1/2\), this is a function between
zero and one.

Index \(\C^{64}\) by \(a\in S\), and define
\begin{equation}
 (E_\eta)_{ab}=\widehat h_\eta(a-b),\qquad
 \psi=\frac1{8}\sum_{a\in S}|a\rangle,\qquad
 U_g|a\rangle=g^{-a}|a\rangle.
 \label{eq:sixty-four-model}
\end{equation}
Coefficients absent from \eqref{eq:deconvolution} are zero.
The Toeplitz matrix \(E_\eta\) is compression of multiplication
by \(h_\eta\) on the Fourier span with frequencies \(S\).
Hence \eqref{eq:six-qubit-margin} implies
\begin{equation}
 0\preceq E_\eta\preceq I,\qquad
 E_\eta,\ I-E_\eta
 \succeq\frac{830\eta-271}{288}I.
 \label{eq:effect-margin}
\end{equation}
There are \(D\alpha_k\) pairs \((a,b)\in S^2\) with
\(a-b=k\). Therefore
\begin{equation}
 \ip{U_g\psi}{E_\eta U_g\psi}
  =\sum_k\alpha_k\widehat h_\eta(k)g^k
  =p_\eta(g).
 \label{eq:sixty-four-identity}
\end{equation}
At \(\eta=1/3\), the two effects have the explicit lower
margin \(17/864\). This gives the six-qubit instance.

For arbitrary \(0<\eta<1/2\), use
\(S_t=\{0,\ldots,t-1\}^3\).
Every support frequency satisfies \(\sum_j|k_j|\leq3\).
For \(t\geq6\),
\begin{equation}
 \alpha_k=\prod_j(1-|k_j|/t)\geq1-3/t,
 \qquad
 \sum_k|\widehat p(k)|(\alpha_k^{-1}-1)
 \leq\frac98\frac{3}{t-3}\leq\frac{27}{4t}.
 \label{eq:general-fejer-cost}
\end{equation}
The choice in \eqref{eq:noise-dimension} makes the deconvolution
loss at most \(\eta\). The same positive Toeplitz construction
reproduces the probabilities in dimension \(t^3=O(\eta^{-3})\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.46\textwidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x={(.83cm,0cm)},y={(.35cm,.28cm)},z={(0cm,.73cm)},font=\small]
\foreach \a in {0,...,3}{\foreach \b in {0,...,3}{\foreach \c in {0,...,3}{
 \fill[gray!45] (\a,\b,\c) circle (1.6pt);
}}}
\foreach \a in {1,...,3}{\foreach \b in {1,...,3}{\foreach \c in {1,...,3}{
 \fill[inkgreen] (\a,\b,\c) circle (2.2pt);
}}}
\draw[inkblue!70] (0,0,0)--(3,0,0)--(3,3,0)--(0,3,0)--cycle;
\draw[inkblue!70] (0,0,3)--(3,0,3)--(3,3,3)--(0,3,3)--cycle;
\foreach \a/\b in {0/0,3/0,0/3,3/3}
 \draw[inkblue!70] (\a,\b,0)--(\a,\b,3);
\draw[arr,inkcopper,line width=1.1pt] (0,0,0)--(1,1,1)
 node[midway,left=3pt] {\(k\)};
\draw[-{Latex[length=1.5mm]}] (0,0,0)--(3.7,0,0) node[right] {\(a_1\)};
\draw[-{Latex[length=1.5mm]}] (3,0,0)--(3,3.7,0) node[right] {\(a_2\)};
\draw[-{Latex[length=1.5mm]}] (0,0,0)--(0,0,3.7) node[above] {\(a_3\)};
\end{tikzpicture}

\smallskip
\(S=\{0,1,2,3\}^3,\quad |S|=64\)

\smallskip
\(\#\{(a,b)\in S^2:a-b=k\}=64\alpha_k\)

\smallskip
\(k=(1,1,1):\quad64\alpha_k=27\)

\smallskip
\((E_\eta)_{ab}=\widehat h_\eta(a-b),\quad
 \widehat h_\eta(k)=\widehat p_\eta(k)/\alpha_k\)
\end{minipage}\hfill
\begin{minipage}[t]{.51\textwidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[inkblue!8] ({12*271/830},0) rectangle (6,3.35);
\draw[-{Latex[length=1.5mm]}] (0,0)--(6.3,0) node[right] {\(\eta\)};
\draw[-{Latex[length=1.5mm]}] (0,0)--(0,3.7)
 node[above,align=center] {optimal finite\\classical error};
\draw[inkblue,line width=1.1pt] (0,3)--(6,0);
\draw[inkgreen,dashed] (0,1)--(4,1)--(4,0);
\fill[inkgreen] (4,1) circle (2.8pt);
\node[inkblue,above left] at (2.8,1.65) {\(1/2-\eta\)};
\node[inkgreen,above right,align=left] at (4.05,1.03)
 {six qubits\\margin \(17/864\)};
\node[inkblue,align=center] at (4.95,2.8)
 {\(D=64\)\\[3pt]\(\eta\geq271/830\)};
\foreach \x/\lab in {0/0,4/{1/3},6/{1/2}}{
 \draw (\x,-.05)--(\x,.05);
 \node[below=3pt] at (\x,0) {\(\lab\)};
}
\node[left] at (0,1) {\(1/6\)};
\node[left] at (0,3) {\(1/2\)};
\node[align=left,anchor=north west] at (0,-.8)
 {\(\eta=0:\) no finite uniformly heralded model.\\[3pt]
  \(\eta>0:\) finite realization, \(D=O(\eta^{-3})\).};
\end{tikzpicture}
\end{minipage}
\caption{Frequency overlaps determine the noisy realization.
At left, the cube contains the 64 program frequencies. For
\(k=(1,1,1)\), the 27 teal points are the possible indices
\(a\in S\) with \(a-k\in S\), giving the multiplier
\(\alpha_k=27/64\). Dividing each Fourier coefficient by its overlap
multiplier gives the Toeplitz effect. At right, the line is the optimal
classical error for every finite number of hidden states. The shaded
region has the 64-dimensional realization, and its marked point has
both effect margin \(17/864\) and classical error \(1/6\).
The obstruction at zero noise is the cubic Gram face in
\cref{fig:dimension-threshold}.}
\label{fig:boundary}
\end{figure}

\subsection{Divergence of memory and the classical radius}

\begin{proof}[Proof of \cref{thm:boundary}: divergence and classical error]\leavevmode\par
Suppose that the least quantum dimension for a realization did not tend
to infinity as \(\eta\downarrow0\). Along a sequence of positive
noise levels, simulators could then be padded to one fixed
dimension. States, binary effects, and the finite list of CPTP
control maps form a compact parameter space. A convergent
subsequence would give a finite simulator whose probability on
every fixed word is the limit \(p(k_w)\), because each such
probability is continuous in these finite parameters.
It would realize the zero-noise experiment, a
contradiction. Hence the minimum realization dimension diverges as \(\eta\downarrow0\).

Finally, \(K=\T^3\) is connected and
\(p_\eta(K)=[\eta,1-\eta]\). The binary formula
\eqref{eq:binary-radius} gives
\eqref{eq:noise-classical-error}. Constant output \(1/2\)
attains it. Together with the explicit quantum constructions,
this completes the proof of \cref{thm:boundary}.
\end{proof}

\FloatBarrier
\section{Normalized probability partitions on the two-torus}
\label{sec:questions}

The dimension threshold concerns heralding. Deterministic scalar
realization imposes a common operator normalization on all outcome
factors. The circle admits that normalization for every finite
trigonometric probability vector by \cref{prop:circle-measurement}, and
\cref{thm:slack-sos} gives it on any compact group when one outcome
is uniformly positive. The two-variable factorization theorem gives
each nonnegative outcome a Hermitian sum of squares, including at its
zeros. The following question asks whether these factors can always
share one normalized measurement.

\begin{question}\label{question:two-torus}
Let \(p_1,\ldots,p_b\) be Laurent polynomials on
\(\T^2=\{(z_1,z_2):|z_1|=|z_2|=1\}\), with
\(p_j(z)\geq0\) and \(\sum_{j=1}^b p_j(z)=1\).
Must there exist a finite-dimensional Hilbert space \(H\), a
continuous unitary representation \(U:\T^2\to U(H)\), a unit
vector \(\psi\in H\), and operators \(E_j\succeq0\) with
\(\sum_jE_j=I_H\), such that
\[
 p_j(z)=\langle U_z\psi,E_jU_z\psi\rangle
 \qquad(z\in\T^2, 1\leq j\leq b)?
\]
\end{question}

A mixed initial state gives the same existence question, since it can
be purified with a trivial action on the added factor. The remaining
case permits every outcome to vanish somewhere. For every
\(0<c<1\), \cref{thm:herald-sos} already realizes the partition
\((cp_1,\ldots,cp_b,1-c)\); the question is whether a finite
carrier always exists at \(c=1\).

\section*{Acknowledgments}
ChatGPT was used in developing arguments, checking calculations,
preparing figures, and editing the exposition.

\end{document}